\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1.12in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{23,64,107}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\cc}{\mathfrak c}
\newcommand{\covM}{\operatorname{cov}(\mathcal M)}
\newcommand{\pow}{\mathcal P}
\newcommand{\UU}{\mathcal U}
\newcommand{\fin}{\mathrm{Fin}}
\newcommand{\eps}{\varepsilon}
\newcommand{\D}{\mathbin{\triangle}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\Veli}{Veli\v ckovi\'c}
\newcommand{\PV}{Perovi\'c and \Veli}
\newcommand{\FV}{Farah and \Veli}
\numberwithin{equation}{section}
\title{Maharam algebras, random reals and minimal extensions}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Talagrand's Maharam algebra adds no random real. In fact no atomless
probability algebra embeds, even by a Boolean embedding, in any of its
nonzero intervals. This gives a negative answer to Prikry's consistency
question about Cohen and random reals. We also construct in ZFC a
continuum of separable Maharam algebras whose nonzero intervals are
simple and which pairwise have no common atomless complete subalgebra
even locally. They give $\sigma$-linked Suslin forcings adding minimal
reals. The least size of a basis in the generic-filter preorder is the
continuum both for atomless Suslin ccc forcings and for atomless
Maharam forcings. Finally, at every infinite density $\kappa$ we construct
homogeneous Maharam algebras of exhaustivity ranks cofinal in $\kappa^+$
into which no nonseparable probability algebra embeds. The proofs use
bounds for covers by marked thin sets, with separate arguments for the
original prices, ranks available on selected cylinders, and supports in
an arbitrary set of coordinates.
\end{abstract}

\tableofcontents

\section{Introduction}

A strictly positive continuous submeasure on a complete Boolean algebra
makes the algebra ccc and its forcing $\omega^\omega$-bounding.
Talagrand \cite{T} proved that such an algebra, called a \emph{Maharam
algebra}, need not admit a strictly positive countably additive probability.
What probability structure can remain inside it? An atomless probability
algebra sitting as a complete subalgebra on an interval would give a random
real below the corresponding condition. Conversely, any name for a random
real would give such a subalgebra.

Prikry asked whether it is consistent with ZFC that every atomless ccc
forcing adds a Cohen real or a random real \cite{V05,V09}. The bounding
property rules out Cohen reals for Maharam algebras. This places particular
weight on the question about random reals for Talagrand's example, asked by
\FV{} \cite[Question 3.6]{FV} and \Veli{} \cite[Question 5.1]{V09}.
Selim \cite[Theorem 3.1]{Sel} proved that in the extension the set of
reals random over the ground model is null for the submeasure computed
from any ultrafilter extending the original one. We show that this set
is empty.

\begin{theorem}\label{thm:T}
For Talagrand's original construction, for every choice of the parameters
as in \cite[(3.3), (3.8), (5.2)]{T} and every free ultrafilter, the
completion is an atomless homogeneous Maharam algebra. No atomless
probability algebra embeds as a Boolean algebra into any nonzero interval.
The same holds for the constructions of \PV{} \cite{PV} for every
admissible norm and of Fremlin \cite[\S394]{F3}, including the binary
variant. In the two norm constructions it suffices that the norm be
integer-valued, monotone, subadditive, one on singletons, zero on the
empty set and unbounded along every infinite set.
\end{theorem}

Here homogeneity means isomorphism to every nonzero principal ideal.
A Boolean embedding preserves the finite operations and the indicated units.
We use \emph{complete} when arbitrary joins are also preserved.
All separability and density assertions about Maharam algebras refer to
the submeasure metric. For the algebras of \cite[\S394]{F3},
Theorem~\ref{thm:T} gives a negative answer to the first question
in 394Z(a) and a positive answer to 394Z(c). We treat the one-symbol
tests of 394Z(a) and the uniform exhaustivity question of 394Z(b)
in Corollary~\ref{cor:symbol}.

These examples give a negative answer to Prikry's question in ZFC, even
within the class of $\sigma$-linked Suslin forcings with Borel predensity.
This settles \cite[Problem 4.7]{Sh666}, \cite[Problem 11.14]{Sh630},
\cite[Question 5.2]{V09} and \cite[GG(a)]{FP}. For atomless Suslin ccc
forcings, the modified dichotomy of \cite{V05} gives a condition
adding a Cohen real or a Maharam completion. In the second case, even
though a single forcing can avoid both kinds of reals, the product
of any two atomless Maharam forcings adds a Cohen real \cite{FV}.

We next ask how far one can restrict \emph{all} complete subalgebras.
A complete Boolean algebra is \emph{simple} if it is atomless and has
no proper atomless complete subalgebra \cite{JS}. Jech and Shelah
\cite{JS96} constructed a countably generated simple algebra in ZFC by
a modification of Sacks forcing. Their tree forcing has an uncountable
antichain. One can prescribe a binary pattern at all sufficiently large
even levels and retain full splitting at odd levels, by their condition
(4). We obtain simplicity together with the Maharam property.
We call a nonzero atomless complete Boolean algebra a common factor of two intervals if
it embeds completely into both.

\begin{theorem}\label{thm:S}
There are separable atomless Maharam algebras $B_z$, $z\in 2^\omega$,
such that every nonzero interval of each $B_z$ is simple and rigid.
For distinct $z,z'$ no nonzero intervals of $B_z,B_{z'}$ have a common
factor. The submeasures on the countable clopen algebra can be chosen to
depend continuously, pointwise, on $z$.
\end{theorem}

In particular there is in ZFC a Suslin ccc forcing adding a minimal real
$r$, so that every new real in $V[r]$ generates $V[r]$. This answers
Judah's question \cite[Problem 11.15]{Sh630} and \cite[Question 5.4]{V09},
as well as the consistency question about the absence of such ccc forcings
in \cite[p.~23]{Gol}. Earlier ccc examples use additional hypotheses,
including CH in Judah and Shelah \cite[Theorem 2.21]{JSh} and a perfect-tree
principle in \Veli{} \cite[Proposition 1]{V91}, the latter giving a
weakly distributive example. Here even a new subset of any ground-model
ordinal generates the full extension. Rigidity also answers
\cite[GG(f)]{FP}.

Following \Veli{} \cite[pp.~209--210]{V05}, write $P\preceq Q$ if $Q$
forces the existence of a $V$-generic filter for $P$. A basis of a class
is a subfamily coinitial for $\preceq$. Throughout, forcings in basis
statements have atomless completions. Write $\cc=2^{\aleph_0}$.

\begin{theorem}\label{thm:B}
The least size of a basis is $\cc$ for the Suslin ccc forcings and
also for all Maharam forcings. Even a family of arbitrary ccc forcings
such that each $B_z$ adds a generic for some member below some condition
has size at least $\cc$.
\end{theorem}

This rules out the consistency of a finite basis asked about in
\cite[\S1]{FV}. The exclusion of common factors is important here.
In Section~\ref{sec:coord} we exhibit continuum many pairwise
incomparable rigid algebras inside one homogeneous example, all sharing
a common factor. For the unrestricted ccc class we give the bounds
$\cc$ and $2^\cc$ and prove equality with the upper bound under
$\covM=\cc$ in Appendix~\ref{sec:mathias}.

Finally, \PV{} \cite{PV} constructed separable Maharam algebras of
arbitrarily high countable exhaustivity rank. For density $\kappa$ the
rank is always below $\kappa^+$ \cite[539T]{F5}. We reach cofinally
many ranks throughout this range.

\begin{theorem}\label{thm:H}
For each infinite cardinal $\kappa$ and each $\alpha<\kappa^+$ there
is a homogeneous atomless Maharam algebra all of whose nonzero intervals
have density $\kappa$ and exhaustivity rank at least $\alpha$. Every
probability algebra embedding as a Boolean algebra in such an interval
is separable.
\end{theorem}

This answers \cite[Question 5.3]{V09} for every uncountable $\kappa$
in the metric density formulation. It gives uncountable ranks as
asked in \cite[GG(c)]{FP} and \cite[539Z(b)]{F5}, and rules out
a general ordinal bound \cite[11E]{FM}. At countable density
Theorem~\ref{thm:T} excludes all atomless probability algebras.
If atomic ones are allowed in that question, a countably infinite
partition already generates $\pow(\omega)$, a probability algebra of
countable metric density.

\subsection*{Proof strategy}
Each construction assigns a price to a clopen set that misses sufficiently
large pieces, called holes, between many pairs of levels. There are two
different uses of a level. It records how much information a hole may
use, and it gives a place to charge the price of a covering set.

For Theorem~\ref{thm:T} the ordinary costs in Talagrand's recursion
always allow his auxiliary sets of every rank. We restrict \emph{both}
kinds of marks by rank and by individual price. The cost of covering
the whole space then grows exponentially with the rank cutoff.
Positive association gives a small selection of cells of an arbitrary
partition that is expensive after every prefix. Repeating on successive
blocks forces a cheap cover to pay separately on many blocks.

For Theorem~\ref{thm:S} we allow a rank on one cylinder and suppress
it on another. A putative common factor supplies tests by simultaneous
bisection. A union of intersections of these tests is cheap where the
rank is present. Where it is absent we first reserve disjoint intervals
to avoid lower ranks, leaving one intersection on which higher ranks
alone are too expensive. We use the same reservations in
Theorem~\ref{thm:H}, where levels now bound the sizes of moving finite
supports. Two estimates for changing coordinates replace compactness
of the collection of clopens of bounded level. A well-founded forest
then supplies both the rank witnesses and the symmetries that exclude
nonseparable probability algebras.

\section{Submeasures, embeddings and forcing}\label{sec:pre}

A submeasure $\nu$ is monotone, subadditive, finite, nonnegative and
zero at zero. It is exhaustive if $\nu(a_n)\to0$ for every disjoint
sequence, and continuous if $a_n\downarrow0$ implies $\nu(a_n)\to0$.
On a complete algebra continuity implies exhaustivity by taking tail
joins. We use $a\setminus b=a\wedge(1-b)$, write $B\res b$ for the
interval with unit $b$, and identify a probability algebra with its
Boolean algebra carrying a strictly positive countably additive probability.

\begin{lemma}\label{lem:metric}
The metric completion of an exhaustive submeasure algebra, after
quotienting by zero distance for $d(x,y)=\nu(x\D y)$, is a Maharam
algebra. Conversely every Maharam algebra is metrically complete.
A subalgebra of a Maharam algebra is complete in the ambient algebra
if and only if it is metrically closed. Complete homomorphisms between
Maharam algebras are uniformly continuous.
\end{lemma}
\begin{proof}
The Boolean operations extend to the completion, being nonexpanding
in each argument, and the extended submeasure is distance to zero.
A disjoint sequence of costs at least $\eps>0$ in the completion could
be approximated with sum of errors below $\eps/2$. Disjointifying the
approximants in order gives disjoint elements of the original algebra
of costs at least $\eps/2$, a contradiction. Here one can perform the
disjointification on representatives even before taking the quotient.
Thus the completion is exhaustive and ccc. Partial joins of a disjoint
sequence are Cauchy, since otherwise disjoint successive finite blocks
have costs bounded away from zero. The metric limit is their join by
closedness of the order. Disjointification gives countable joins, and
ccc gives all joins by taking a maximal disjoint family of positive
elements each below some member of the given family. Taking successive
differences of a decreasing sequence now gives continuity.

Conversely, continuity gives countable subadditivity by taking partial
joins. From a Cauchy sequence take a subsequence with summable successive
distances. The tail joins of the successive symmetric differences tend
to zero in cost, so the subsequence converges to its Boolean liminf.
This proves completeness and also shows that complete subalgebras
are closed. A closed subalgebra contains the limits of finite partial
joins and hence all joins. Finally, if source costs tend to zero
while image costs stay above a positive threshold, pass to a subsequence
of summable source costs. Its tail joins decrease to zero, as do their
images, a contradiction. Apply this to symmetric differences.
\end{proof}

In particular the metric uniformity on a Maharam algebra is intrinsic.
A finite partition in the completion can be approximated by a partition
in the original algebra with arbitrarily small sum of errors. Approximate
each cell, disjointify in order and take the last cell to be the remaining
part of the unit.

\begin{lemma}\label{lem:defect}
Let $f:A\to B$ be a Boolean embedding of a Maharam algebra into a
complete ccc algebra. For some $b>0$ in $B$ the map $a\mapsto b\wedge f(a)$
is a complete embedding into $B\res b$.
\end{lemma}
\begin{proof}
Let $d$ be the join of all $\bigwedge_n f(a_n)$ with $a_n\downarrow0$
in $A$. A countable list of such sequences suffices by ccc.
Given $a>0$, choose one term of each listed sequence so that the sum
of their submeasures is less than the submeasure of $a$. Their join $c$
has $f(c)\ge d$ and $a\setminus c>0$. Hence $(1-d)\wedge f(a)>0$.
Restriction to $b=1-d$ preserves decreasing meets equal to zero, thus
countable joins, and by ccc of $A$ all joins.
\end{proof}

\begin{lemma}\label{lem:partition}
In an atomless Maharam algebra each positive element admits finite
partitions into positive parts of arbitrarily small maximum cost.
In an atomless probability algebra it admits a partition into any
prescribed finite number of equal parts.
\end{lemma}
\begin{proof}
Each positive remainder has an arbitrarily small positive part, by
splitting off an infinite disjoint sequence. Take a maximal disjoint
family of small positive parts. It covers the element and is countable.
Combine a sufficiently late tail into one small part by continuity.
For a probability, a maximal subelement of measure at most a given
target exists by Zorn's lemma, since chain suprema are countably
attained. A shortfall could be filled in part by a small positive piece.
\end{proof}

\subsection{Forcing consequences}\label{sec:forcing}
We identify a forcing with its Boolean completion, ordered with smaller
conditions stronger. For nonzero $q$ in $Q$ a name below $q$ for a
$V$-generic filter on $P$ gives a complete homomorphism
$P\to Q\res q$ by taking Boolean values of filter membership.
Preservation of maximal antichains gives completeness. The kernel is
principal, so this is equivalent to a complete embedding of $P\res p$
for some $p>0$ into $Q\res q$. Conversely an embedding lets one pull
back the generic filter and extend it from the interval. In particular
$P\preceq Q$ uses $q=1$.

A name for a random real gives such a homomorphism from the fair-coin
probability algebra. Send a ground-model Borel code to the Boolean value
of membership of the real in the interpreted set. Null codes have
value zero, and complements and countable joins are preserved. Thus
a nonzero condition forcing randomness gives a complete atomless
probability subalgebra on that interval. Conversely, repeated equal
splitting in such a subalgebra gives a sequence of bits with fair product
law, hence a random real by induction on Borel codes.

Every Maharam forcing is bounding. For a name $\dot f$ in $\omega^\omega$
choose $g(n)$ so that the Boolean value of $\dot f(n)>g(n)$ has cost
at most $2^{-n}$. Continuity gives this choice, and the costs of the
tail joins tend to zero. A Cohen real would give an unbounded function
by enumerating the positions of its ones.

For a separable atomless Maharam algebra the positive part is Polish.
Order and incompatibility are relatively closed and every condition
has a neighborhood of pairwise compatible conditions. Second countability
gives $\sigma$-linkedness. A Borel copy in Baire space gives a Suslin
presentation. The generic decisions on a countable metrically dense
algebra give a new real, since a positive element deciding the entire
dense algebra would decide every element by continuity and be an atom.
Predensity of $(p_n)$ below $q$ is the Borel test
\[
                 \inf_m \nu\Big(q\setminus\bigvee_{n<m}p_n\Big)=0 .
\]
Indeed the decreasing remainders have meet zero precisely for
predensity. Since ccc gives properness, Shelah's
\cite[Definition 1.13 and Proposition 2.9]{Sh630}, with the presentation
and incompatibility codes as parameters, gives a locally
$(\aleph_0,\aleph_0)$-snep definition.

\subsection{Homogeneity from symmetries}
We will use the following consequence of Kawada's theorem twice.

\begin{lemma}\label{lem:kawada}
Suppose $B$ is a complete ccc algebra on which a group $G$ of automorphisms
is ergodic, meaning that only zero and one are fixed by the whole group.
If no nonzero interval admits a strictly positive probability, then
$B$ is isomorphic to each nonzero interval by countably many pieces of
elements of $G$.
\end{lemma}
\begin{proof}
Say two elements match if they have countable partitions paired by
elements of $G$. Matches induce interval isomorphisms, restrict to
subelements and compose by refinement. For $b>0$ the group of
automorphisms of $B\res b$ given piecewise by $G$ is ergodic. Indeed
the translates of any positive element cover the unit by ergodicity.
For two disjoint positive parts of $b$, swap a subpiece of one with a
positive translate inside the other, fixing the rest.

Kawada's theorem \cite[395Q]{F3} implies that this group on $b$ fails
full non-paradoxicality. By \cite[395E(ii)]{F3} there are disjoint
positive $b_i\le b$, $i<\omega$, matching one another. Here ccc makes
the equidecompositions countable and refinement expands the piecewise
maps into elements of $G$. Disjointify a countable cover of the unit by
translates of $b_0$. Match each piece back inside $b_0$, then into its
own $b_i$. This gives a match $f$ from the unit onto some $d\le b$.
For $e=\bigvee_{n\ge0}f^n(1-b)$ we have $f(e)=e\wedge b$. Use $f$ on
$e$ and the identity on $1-e$ to match the unit onto $b$.
\end{proof}

\section{The original constructions and random reals}\label{sec:old}

We keep the original prices in this section. The main point of the
proof is Lemma~\ref{lem:floor}. Its restriction on the price of each
member of a cover lets us discard low ranks one at a time without
changing the price formula. Lemmas~\ref{lem:assoc} and~\ref{lem:charge}
then test any putative probability subalgebra against this estimate.

\subsection{Marks, holes and projections}\label{sec:marks}

We give the precise common notation for \cite[\S\S3--5]{T},
\cite[\S\S3--4]{PV} and \cite[394A--H]{F3}.

Number coordinates from 1. A level $m$ fixes the first $m$ coordinates, and a block is
$(m,n]$. In Talagrand's product the $i$-th alphabet has size $2^i$. In the versions
without $D$ marks (Perovi\'c--\Veli{} and Fremlin) shift the \emph{coordinates} up by
one, keeping levels unchanged. Write $T$ for the product, $[u]$ for the cylinder of a prefix $u$, and $\rho$ for cardinality in
the first case, the given norm in the second. We use monotonicity, subadditivity and
$\rho(I)\le |I|$, with singletons of norm one.

At finite depth $p$ the following marks $(X,I,w)$ are available, with $X$ clopen and
$I$ a finite set of levels. We call $w$ the price. A covering cost is the infimum of
total prices of finite covers by the indicated marks. Retain a mark's type and rank
$k$ even if the same set can be marked in several ways. The exponents are
$a_k=(k+5)^{-3}$ in Talagrand and Perovi\'c--\Veli{}. Fremlin allows nonincreasing
$0<a_k\le 1/(k+4)$ with $\sum a_k\le1/2$. In the systems without $D$ marks the norm is integer-valued and unbounded on initial segments
of every infinite set. No assumption on how the norm changes under
shifts is needed in this section. The prices satisfy
\[
w\ge 2^{-k}(A_k/\rho(I))^{a_k},\qquad 0<\rho(I)\le A_k.
\]

Talagrand uses equality. The price changes below use the exact ratio of the norms raised to $a_k$.

\begin{itemize}
\item Type $D_k$ occurs only in Talagrand, for \emph{all} $k\ge1$ regardless of $p$.
Here $A_k=N(k)\ge 2^{k+6}2^{(k+5)/a_k}$, and the set requires $x_i\ne t_i$ at each
$i\in I$, for fixed symbols $t_i$.
\item Type $E_{k,p}$ occurs for $1\le k<p$ in Talagrand and $0\le k<p$ in the versions
without $D$. Here $A_k$ is Talagrand's $M(k)$, Perovi\'c--\Veli{}'s $M_k$ or Fremlin's
$N_k$. In all cases $A_k\ge 2^{(k+4)/a_k}$. For every $i<j$ in $I$ and every prefix
$u$ of length $i$ there is a clopen hole $H$ depending on $(i,j]$ with $[u]\cap H\cap
X=\varnothing$ and cost at least one under the defining next-stage cost. This cost
allows all $E_{\ell,p}$ with $\ell>k$ and all available $D$ marks. In
Perovi\'c--\Veli{} the hole has cost strictly greater than one.
\end{itemize}

For a prefix $u$ of length $m$ project $X\cap[u]$ onto $(m,n]$ and lift back to $T$,
denoting the result by $P_{u,n}X$. We allow $n=\infty$. On retaining nonempty
$J\subseteq I\cap(m,n]$ there is a mark covering this projection at price
\begin{equation}\label{eq:t1}
w(\rho(I)/\rho(J))^{a_k}.
\end{equation}

For $D$ retain the inequalities on $J$. For $E$ use the projection itself, allowing
also level $m$ in $J$. A hole between retained levels survives by inserting $u$ before
taking the original hole. We may also just trim $I$ without projecting.

In detail, for a prefix of length $b\in J$ first replace its initial
$m$ entries by $u$. A hole for the resulting prefix up to any later
$c\in J$ excludes the projected set, since every coordinate in $(b,c]$
is retained. In the case $n=\infty$ the projection is just the section
obtained by inserting $u$.

Write $\nu$ for the limiting submeasure. With $D$ marks present, the
limit is taken on \emph{marks}. A fixed $E$ mark of rank $k$ is admitted
when it is admitted at that rank for $\UU$-many depths $p$, and every
$D$ mark is retained \cite[(4.1)]{T}. Here $\UU$ is the chosen free
ultrafilter. The limiting cost is the covering cost using these marks.
In particular \eqref{eq:t1} holds in the limit system and each finite
list there is realized simultaneously at $\UU$-many depths. Without
$D$ marks, $\nu$ is the ultralimit of the unrestricted finite-depth
costs. In both cases
\begin{equation}\label{eq:t2}
 \nu(Z)<d\ \Longrightarrow\
 Z\text{ has a cover costing less than }d
 \text{ at }\UU\text{-many depths}.
\end{equation}
The empty cover costs zero and an unavailable cover has cost infinity.
The unit has a finite upper bound independent of depth $p\ge1$ in
the systems without $D$ marks, by using a singleton level at rank
zero. With $D$ marks, two different forbidden symbols at one coordinate
give a finite cover independent of depth.
Exhaustivity for Talagrand's system is \cite[Theorem 4.1]{T}.
We verify it below for the systems without $D$ marks, including arbitrary
finite alphabets with infinitely many nontrivial coordinates.

\subsection{A growing lower bound at the original prices}

For $r\ge1$ let $\theta_{r,p}$ be the clopen covering cost at depth $p$ admitting only
marks of rank at least $r$, each of price at most one. Both restrictions apply also to
$D$. Missing covers cost infinity.

\begin{lemma}[Restricted cost of the unit]\label{lem:floor}
For every $r\ge1$ and every depth $p$,
\begin{equation}\label{eq:t3}
\theta_{r,p}(T)\ge 2^r.
\end{equation}

In particular the unrestricted cost of $T$ at every depth is at least one, since rank
zero has price at least one.
\end{lemma}
\begin{proof}
Fix $p$. To allow for repeated trimming put $c_1=1$ and $c_{k+1}=4^{a_{k+1}}c_k$, so
$c_k<2$ by summing the exponents. By $A_k\ge 2^{(k+4)/a_k}$, every rank-$k$ mark of
price at most two satisfies
\begin{equation}\label{eq:t4}
\rho(I)\ge 2^{3/a_k}\ge 2^{3k+10}.
\end{equation}

Suppose a finite cover of ranks $\ge k$, individual prices $\le c_k$ and total price
$<2^k$ exists, $k\ge1$. We remove rank $k$ while preserving these bounds with $k+1$ in
place of $k$, never increasing the maximum rank. Iteration past the original maximum
is impossible.

There are $s<2^{2k}$ rank-$k$ marks. If $s=0$ there is nothing to remove. Put
$t=2^{k+4}$. Select $t+1$ points from each of their level sets in successive, pairwise
separated groups, one group per mark. Indeed $|I|\ge s(t+1)$ by \eqref{eq:t4}. This is
the cardinality form of Roberts' selection argument used in \cite{T,PV}. Choose the
set with earliest $(t+1)$-st point, take its first $t+1$ points and discard everything
up to that point in all other sets. Each loses at most $t+1$ points. Repeat.

For $h=1,\ldots,t$ use in each group with selected points $v_1<\cdots<v_{t+1}$ the
interval $(v_h,v_{h+1}]$ for type $E$, or the singleton $(v_{h+1}-1,v_{h+1}]$ for type
$D$. Call their union $W_h$. These unions are disjoint. A higher-rank mark is
exceptional for $h$ if
\[
\rho(I\setminus W_h)<\rho(I)/2 .
\]

It is exceptional for at most one $h$, since any two complements cover $I$. Choose $h$
for which the exceptional marks have total price $<2^k/t=1/16$. Write $W=W_h$.

Each exceptional mark has $\rho(I\cap W)>\rho(I)/2$, so assign it to an interval
$(i,j]$ of $W$ where $\rho(I\cap(i,j])\ge\rho(I)/(2s)$. By \eqref{eq:t4} this interval
cannot be a singleton. Thus it belongs to a rank-$k$ mark of type $E$. For any prefix
at $i$, \eqref{eq:t1} projects the assigned marks into that block at a price factor at
most $(2s)^{a_{k+1}}\le 2^{(2k+1)/(k+5)}<4$. These marks are allowed in the next-stage
cost defining the hole, and their total price is $<1/4$. Choose a word in the hole
outside all their projections. On an interval belonging to type $D$ use the forbidden
symbol.

Define $\Gamma:T\to T$ by copying the input outside $W$ and inserting these words in
order, using the \emph{output} prefix at each step. This map preserves prefix
agreement and misses all rank-$k$ and exceptional sets. For a remaining mark of rank
$\ell>k$ retain $J=I\setminus W$, deleting also the last point of the original $I$ at
or before each left endpoint $i$, when present. Then
$\rho(J)\ge\rho(I)/2-s\ge\rho(I)/4$.

For type $D$, the retained inequalities cover the inverse image under $\Gamma$. For
type $E$, the inverse image is thin on $J$ with the same defining cost. Indeed if
$b<c$ are retained, let $d$ be the original successor of $b$ in $I$. Then $d\le c$ and
$(b,d]$ misses $W$, since otherwise $b$ was removed in $W$ or as the last point at or
before an intervention. The input prefix fixes the output prefix at $b$, and the hole
up to $d$ is copied unchanged. Thus the price factor in \eqref{eq:t1}, bounded by $4^{a_\ell}\le
4^{a_{k+1}}$, suffices. These new marks cover $T$, have individual prices $\le c_{k+1}$
and total price $<2^{k+1}$.
\end{proof}

\subsection{Finite alphabets and exhaustivity}\label{sec:alph}
For the systems without $D$ marks we need the larger unrestricted
unit bound and the covering argument of \cite{PV,F3}. We record the
details to include the two-symbol case of \cite[394Z(b)]{F3}.
For these systems write $\nu_{k,p}$ for the covering cost at ranks
at least $k$.

\begin{lemma}[Unrestricted unit bound]\label{lem:unrestricted}
For $0\le k\le p$, $\nu_{k,p}(T)\ge8$.
\end{lemma}
\begin{proof}
Let $c_0=8$, $c_{k+1}=4^{a_k}c_k\le16$. We prove the stronger bound $\nu_{k,p}(T)\ge c_k$ by downward induction
from the empty terminal system. In the proof of
Lemma~\ref{lem:floor} use total price $<c_k$ with no individual cap. Then $s<2^{k+4}$
and every rank-$\ell$ mark has norm $\ge 2^{2\ell+12}$ by \cite[394B(b)(ii)]{F3} or
the formula $M_\ell=2^{2\ell+12}2^{(\ell+4)/a_\ell}$ in \cite{PV}. Take $t=2^{k+7}$,
so $s(t+1)\le 2^{2k+12}$. Exceptional marks have total price $<1/8$, and their
projected price factor is at most $(2s)^{a_{k+1}}\le2$. All surviving inverse images
together cost $<4^{a_k}c_k=c_{k+1}$. This proves the induction, including $k=0$.
\end{proof}

Here is a useful form of the covering argument. For a level-$n$
clopen $E$ with $\nu(E)<2$, at each of $\UU$-many depths take a
cover costing less than two. In each mark take the first level $l$
at which the norm of the levels up to $l$ reaches half the original
norm. Project the mark onto the first $l$ coordinates and collect
these projections into a union $C_l$ for $l\le n$. They cost in total
less than four. For every $j\le n$,
\[
                 \Int_j E\subseteq\bigcup_{l\le j}C_l ,
\]
where $\Int_j$ denotes the union of level-$j$ cylinders contained in
the set. Otherwise a missed cylinder would be covered by marks with
$l>j$. Their levels beyond $j$ retain at least half the norm by
subadditivity. Projecting after that prefix would cover the unit for
less than four. Since there are finitely many choices up to level $n$,
we obtain such $C_l$ with $\sum_{l\le n}\nu(C_l)\le4$ in the limit.

Consequently, if all initial unions of a sequence of clopens $F_i$ cost
at most one, then for every $\eta>0$ a clopen $C$ of cost at most four
satisfies $\nu(F_i\setminus C)\le\eta$ for all $i$. Indeed apply the
preceding argument to those unions, with terminal levels tending to
infinity, and pass diagonally to choices constant at each fixed level.
The resulting sequence has sum of costs at most four, and covers each
$F_i$ already by its determining level. Truncate with tail cost at most
$\eta$.

For disjoint clopens $E_i$ fix a starting level $m$. For each prefix
$u$ at $m$ apply this observation to $F_i=P_{u,\infty}E_i$. If an
initial union costs more than one, use that union as a hole. Otherwise
use $T\setminus C$, of cost at least four. In the latter case the hole
must ignore the first $m$ coordinates. To ensure this, take the union
of its translates by the finite group of symbol permutations on these
coordinates. Costs are invariant by induction in the construction.
Since the $F_i$ ignore the prefix, the error increases by at most the
size of the group. Thus for any $\eta>0$ we obtain a common end level
$n>m$ and holes $H_u$ on $(m,n]$ of cost greater than one with
\[
     X=T\setminus\bigcup_{|u|=m}([u]\cap H_u),
                  \qquad\limsup_i\nu(E_i\setminus X)\le\eta .
\]
Here we allocated the error among finitely many prefixes and used
$E_i\cap[u]\subseteq F_i$.

Starting at any level, repeat with successive end levels and total error
at most $\eta$ until the set of levels has norm $A_k$. This happens
after finitely many steps, since the norm is unbounded along infinite
sets and increases by at most one per point. The intersection of the
resulting $X$'s has a rank-$k$ mark of price $2^{-k}$ at $\UU$-many
depths. Indeed, between any two levels use the first intervening hole.
Its cost is strictly greater than one at the unrestricted limit and
therefore also for the defining next-stage costs at $\UU$-many depths.
It follows that $\limsup_i\nu(E_i)\le2^{-k}+\eta$. This proves
exhaustivity. Lemma~\ref{lem:metric} now applies to all three systems.

\subsection{One small choice works after every prefix}

Fix $r\ge1$, put $L=2^r$ and $N=L^2$. Define a bounded submeasure on clopens by
\[
\theta(Z)=\lim_{p\to\mathcal U}
                                  \min(L,\theta_{r,p}(Z)).
\]

By \eqref{eq:t3}, $\theta(T)=L$.

\begin{lemma}[Simultaneous selection]\label{lem:assoc}
Let $m$ be a level with $P$ prefixes. Given \emph{any} partition into $M>N^{P+1}$
clopens $Z_j$ determined by level $n>m$, there is a set $J$ of at most $2M/N$ indices
such that
\begin{equation}\label{eq:t5}
\theta\left(P_{u,n}\bigcup_{j\in J} Z_j\right)
                 \ge L/N=1/L\qquad (|u|=m).
\end{equation}
\end{lemma}
\begin{proof}
For each fixed $u$ the sections partition $T$. Color the labels independently and
uniformly in $N$ colors. At least one color has section cost $\ge L/N$ by
subadditivity. Thus color one, a Bernoulli $(1/N)$ subset $J$, succeeds with
probability at least $1/N$. The success events for different prefixes are increasing
in $J$, so their intersection has probability at least $N^{-P}$. Indeed two increasing
indicators on independent bits have nonnegative covariance by conditioning on the last
bit, inducting on the others and using that both conditional means increase. Apply
this repeatedly to intersections. Finally $\Pr(|J|>2M/N)\le N/M<N^{-P}$ by the
variance bound. This proves \eqref{eq:t5}.
\end{proof}

\subsection{Separate charges to separate blocks}

\begin{lemma}[Charging disjoint blocks]\label{lem:charge}
Let $C$ be a clopen of positive cost, determined at level $m_0$. Take $L$ successive
blocks $(m_{i-1},m_i]$, $1\le i\le L$, and clopens $U_i$ determined at $m_i$ such that
$\theta(P_{u,m_i}U_i)\ge1/L$ for all $|u|=m_{i-1}$. Then
\begin{equation}\label{eq:t6}
\nu\left(C\cap\bigcup_{i=1}^{L} U_i\right)
                 \ge d:=\min\{\nu(C)/4,1/8\}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose there is a counterexample. We use one covering system for the whole argument.

\begin{itemize}
\item For Talagrand use the actual limit \emph{marks}. Projection \eqref{eq:t1} holds
for them, since the projected mark is the same at every depth realizing the original
mark. For $D$ take the same retained inequalities at every such depth. By simultaneous
realization, every cover by ranks $\ge r$ and individual prices $\le1$ costs at least
$\theta$ of the set covered.
\item For the versions without $D$ choose a single depth $p$ at which the cost of $C$
is $>2d$, the left-hand set in \eqref{eq:t6} costs $<d$, and all finitely many
sections in \eqref{eq:t5} for the $U_i$ have $\theta_{r,p}$ cost $>1/(2L)$. These
requirements hold on an ultrafilter-large set.
\end{itemize}

In both systems $C$ costs at least $2d$, $T$ costs at least one, and the indicated
sections cost at least $1/(2L)$ with the restrictions on rank and price. Take a cover
in \eqref{eq:t6} of price $<d$.

For a block $W=(m,n]$ call a mark concentrated there if $\rho(I\setminus
W)<\rho(I)/2$. Each mark concentrates on at most one block, since for two disjoint
blocks the two complements in $I$ cover $I$. Among the other marks, project those with
$\rho(I\cap[0,m])\ge\rho(I)/4$ onto the first $m$ coordinates. By \eqref{eq:t1} they
cost $<2d$, so some prefix $u$ inside $C$ misses all of them. The remaining
nonconcentrated marks have $\rho(I\cap(n,\infty))\ge\rho(I)/4$.

The projections of the concentrated marks on $(m,n]$ after $u$ cover $P_{u,n}U_i$ for
this block. Otherwise a missed word following $u$ gives a whole length-$n$ cylinder
inside $C\cap U_i$ covered by the remaining nonconcentrated marks. Projecting those
after that word onto the tail costs $<2d<1$ and covers $T$. This is impossible.

There are fewer than $L/8$ marks of rank $<r$, each costing at least $1/L$. On more
than $7L/8$ blocks all concentrated marks therefore have rank $\ge r$. Their
projections retain more than half the norm, so the price factor is at most two and
individual prices stay below one. On each such block the original concentrated marks
cost at least $1/(4L)$. Their total price exceeds $7/32>d$, proving \eqref{eq:t6}.
\end{proof}

\subsection{Exclusion in every interval}

\begin{proposition}\label{pr:no}
No nonzero interval of the completion admits a Boolean embedding of an atomless probability algebra.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:defect} it suffices to consider complete subalgebras. Suppose $A$ is
a complete atomless probability subalgebra of $B\res b$, $b>0$, with strictly positive
probability $\lambda$. Put $\eps=\min(\nu(b),1)/64$. Choose a clopen $C$ within $\eps$
of $b$, so the $d$ in \eqref{eq:t6} is at least $8\eps$. Start at a level determining
$C$.

For any $r\ge1$ build the $L=2^r$ blocks successively, with $N=L^2$.
Once the starting level $m$ of a block
is known, take $M>N^{P+1}$ as in Lemma~\ref{lem:assoc} and partition $b$ in $A$ into
$M$ equal parts by Lemma~\ref{lem:partition}. Add $1-b$ to the first part and
approximate this partition of the unit by a clopen partition with \emph{sum} of errors
below $\eps/L$. Choose the end level $n>m$ determining it. Apply \eqref{eq:t5} to
obtain $U_i$, and take the corresponding union $a_i$ of the original parts of $b$.
Thus
\[
\lambda(a_i)\le 2/N,\qquad
       \nu(a_i\D (b\wedge U_i))<\eps/L.
\]

For $a=\bigvee_{i=1}^L a_i$ we obtain
$\lambda(a)\le 2/L$ and $\nu(a)\ge d-2\eps\ge 6\eps$ by \eqref{eq:t6}. As $r\to\infty$
this contradicts continuity on the complete subalgebra. A subsequence of summable
probabilities has tail joins decreasing to zero, hence of vanishing cost.
\end{proof}

\subsection{Symmetry and one-symbol tests}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:T}]
Write $G$ for the countable group of independent symbol permutations with finite
support. The submeasures in the statement are invariant under $G$ by their defining
inductions. This also shows atomlessness for each full completion. Any atom would lie
under one cylinder at each length. All branches are equivalent under arbitrary
products of symbol permutations, still isometries by the same induction. The branch
meets would then be uncountably many disjoint positive elements, contrary to ccc.

Suppose $b$ is fixed by $G$ and both $b$ and $1-b$ have cost $>8\delta$, where
$0<\delta<1/16$. Choose a clopen $C$ within $\delta$ of $b$, determined at level $m$.
There is also a clopen $F$ within $\delta$ of $b$ ignoring the first $m$ coordinates.
Indeed approximate $b$ with error smaller than $\delta$ divided by the size of the
finite group on the first $m$ coordinates, then take the union of its translates under
that group.

Thus $C$ and its complement each cost $>7\delta$, but $C\D F$ costs $<2\delta$. Work
with Talagrand's limit marks, or at a common finite stage retaining these strict
inequalities in the other constructions. Take a cover of the difference of price
$<2\delta$. Project those marks with at least half their norm on levels $\le m$ to the
prefix, at total price $<4\delta$. Some prefix in $C$ and some prefix outside $C$ both
miss the projections. Projecting the remaining marks after these two prefixes covers
$T\setminus F$ and $F$, respectively, each for $<4\delta$. This contradicts the unit
lower bound of one.

Hence the only invariant elements are zero and one. For $a>0$ the join of all its
translates is one, proving ergodicity.

By Proposition~\ref{pr:no} no nonzero interval admits a strictly positive probability.
Lemma~\ref{lem:kawada} gives homogeneity. The forcing conclusions in the
introduction follow from Section~\ref{sec:forcing}.
\end{proof}

\begin{corollary}\label{cor:symbol}
In either norm construction without $D$ marks choose one nonconstant
binary test per coordinate on any infinite collection of nontrivial
coordinates. The closed algebra generated by these tests is atomless,
and the submeasure on the finite Boolean combinations is not uniformly
exhaustive. In particular the answers to the uniform exhaustivity
questions of \cite[394Z(a,b)]{F3} are negative.
\end{corollary}
\begin{proof}
For each nontrivial coordinate $i$, choose any nonempty proper subset of the alphabet
and record the bit indicating membership. Each single-symbol cylinder costs at least
two at every depth. In the one-based notation of the block proof, a putative cover of
$x_i=t$ of cost $<2$ has no mark concentrated on $(i-1,i]$, by the norm bound in
Lemma~\ref{lem:unrestricted}. Project the marks with at least a quarter of their norm
before $i$ onto the prefix at $i-1$. They cost $<4$ and miss some prefix. Append $t$
to it. Project all remaining marks onto the tail after $i$. They cover the unit for
$<4$, a contradiction.

A word specifying test outcomes on many coordinates is thin on the levels immediately
preceding those coordinates. The opposite outcome contains a single symbol, which
gives a hole of cost at least two. Once the norm of those levels reaches $A_k$, the
word costs at most $2^{-k}$ by trimming the levels to norm exactly $A_k$ and using a
rank-$k$ mark. Thus the closed algebra generated by tests on any infinite set of
nontrivial coordinates is atomless.

Uniform exhaustivity means that for each $\eps>0$ there is a finite bound on the size
of disjoint families of cost at least $\eps$ per member. This property on the algebra
of finite tests would extend to its closure. Indeed any finite disjoint family of cost
$\ge\eps$ can be approximated by a disjoint family in the dense algebra of costs
$\ge\eps/2$ by approximating and disjointifying. By the Kalton--Roberts criterion in
\cite[393D]{F3} this complete atomless subalgebra would be measurable, contrary to
Proposition~\ref{pr:no}. This deals in particular with the tests $x_i=z_i$ for any
fixed $z$ and with the full binary clopen algebra.
\end{proof}

These proofs also apply to the cardinality norm and parameters of
Fremlin's earlier note \cite{FT}. They answer 3A(a) and 3C there
negatively and 3A(c,d) affirmatively. In particular the countable
group used above is already ergodic and preserves the submeasure.

\section{The embedding order inside one homogeneous algebra}\label{sec:coord}

Fremlin \cite[3A(e)]{FT} asks for a rigid atomless complete subalgebra
inside his example with the cardinality norm. We obtain such subalgebras
for a particular covering norm in the construction of \cite{PV}.
The point of the norm is to make every sufficiently cheap mark far
out in the coordinates use many levels, even when its norm is small.
We use the zero-based indexing of \cite{PV}. A level $m$ fixes coordinates $<m$ and a block
is $[m,n)$. We use a balanced binary test on each coordinate $i\ge1$
of the alphabet of size $2^i$. For $S\subseteq\{1,2,\ldots\}$ let $B_S$
be the closed algebra generated by the tests on $S$. These algebras are
complete by Lemma~\ref{lem:metric}, and atomless for infinite $S$ by
Corollary~\ref{cor:symbol}. They are then homogeneous as well. Indeed the
proof of ergodicity in Section~\ref{sec:old} works with the group of
finite flips of the tests, interchanging the two halves of each alphabet.
Both approximants there are taken in the test algebra, so that
symmetrization really does eliminate the first $m$ coordinates. Apply
Lemma~\ref{lem:kawada} using Theorem~\ref{thm:T}.

Use the norm $\rho$ given by the least number of sets $J$ needed to
cover a finite set, where
\[
                    |J|\le L_{\min J},\qquad L_m=2^{20m+50}
\]
for nonempty $J$. The empty set has norm zero. This is the covering
norm of an admissible family in \cite[\S2]{PV}, and a PV norm in
the sense of \cite[394A]{F3}. The defining family is hereditary and
preserved by moving points to the right, so such moves do not increase
the covering number. It is compact in $2^\omega$ since a
limit with first element $j$ has size at most $L_j$. If the norm were
bounded on the initial segments of an infinite set, a fixed finite
number of members would cover it by compactness.

\begin{lemma}\label{lem:tail}
Fix $m\ge1$. At any finite depth a cover of $T$ by marks with
$I\subseteq[m,\infty)$ and individual prices at most $1/2$ costs
at least $4^m$.
\end{lemma}
\begin{proof}
Set $r=2m+1$. In a cheaper cover, the $s$ marks of ranks below $r$
number less than $2^{4m}$. Each has norm greater than one by the price
formula, hence more than $L_m$ levels. We perform one removal step as
in Lemma~\ref{lem:floor}, treating all $s$ marks together. For $s>0$
take $t=2^{2m+4}$. Since $s(t+1)<L_m$, the same selection supplies $s$
successive intervals such that marks of rank at least $r$ losing more
than half their norm have total price below $4^m/t=1/16$. Assign each
such mark to an interval capturing at least $1/(2s)$ of its norm.
Projection costs a factor at most $(2s)^{1/(r+5)^3}<2$. These projections
are allowed in the defining cost of every one of the $s$ holes, since
the projected ranks exceed all the removed ranks. Insert words avoiding
them inside the holes, using each output prefix as before.

Every surviving mark has original norm at least $2^{3(r+5)^3}>4s$.
Deleting also the last level at or before each intervention leaves at
least a quarter of the norm. The inverse images thus cost at most twice
their original prices. This gives a cover with ranks at least $r$,
individual prices at most one and total price less than $2^r$, contrary
to \eqref{eq:t3}. If $s=0$ the contradiction is immediate.
\end{proof}

\begin{lemma}\label{lem:sparse}
For each $q>0$ in $B_S$ and every sufficiently large $m$, every
partition of $q$ in $B_S$ into $4^m$ parts, allowing empty parts, has
a union of at most $2^{|S\cap[0,m)|}$ parts of cost at least
$\min(1,\nu(q))/8$.
\end{lemma}
\begin{proof}
First take a level-$m$ clopen $C$ on the tests in $S$, and a partition
of the space into $4^m$ clopens on these tests. At a fixed depth $p$,
after each prefix at $m$ the sections partition the space. By
Lemma~\ref{lem:tail} some cell's section costs at least one under its
restrictions. Sections agree when the tested prefix bits agree. Choosing
one label per such pattern gives a union $U$ with this section bound
after every prefix.

We claim $\nu_{0,p}(C\cap U)\ge\min(1/4,\nu_{0,p}(C)/2)$.
Given a cheaper cover, project marks having at least half their norm
below $m$ onto the prefix. They cost less than $\nu_{0,p}(C)$.
After a missed prefix in $C$, project all other marks onto the tail
and retain their levels at least $m$. The individual prices stay below
$1/2$ and the total price is less than one, contradicting the section
bound. The maximum over finitely many eligible unions passes to the
ultralimit. Approximation by clopen partitions gives the same estimate
for arbitrary partitions of the unit in $B_S$. Now take $C$ within
$\min(1,\nu(q))/8$ of $q$ and all $m$ beyond its determining level.
Extend the given partition by adding $1-q$ to the first part and
intersect the selected union with $q$ in place of $C$. This gives
the assertion.
\end{proof}

\begin{theorem}\label{thm:degree}
Inside this one algebra there are homogeneous complete subalgebras
realizing $(\pow(\omega)/\fin)^+$ under complete embeddability and
under $\preceq$. There are also $\cc$ rigid atomless complete
subalgebras, pairwise incomparable even on nonzero intervals, with
a common atomless complete subalgebra.
\end{theorem}
\begin{proof}
Start with any infinite $S\subseteq\{1,2,\ldots\}$. Choose successive finite blocks
$F_n=S\cap[m_{n-1},m_n)$, starting with $m_0=0$, so that
\[
\rho(F_n)\ge M_{m_{n-1}+n}\qquad(n\ge1).
\]
This is possible on every infinite tail. Write $H_n=2^{m_{n-1}}$. By the proof of
Corollary~\ref{cor:symbol}, specifying a word on $F_n$ costs at most $2^{-m_{n-1}-n}$.
Thus in any interval where the full block is available, its word partition has at most
$2^{m_n}$ labels and \emph{every} union of at most $H_n$ words costs at most $2^{-n}$.

\emph{Separation.} Let the source and target be complete subalgebras of the intervals
at $p,q\in B_S^+$, respectively. Suppose there is an infinite set $I$ of block indices
such that the source contains the word partition of $F_n$ restricted to $p$ for every
$n\in I$, while the entire target lies in $B_{S\setminus\bigcup_{n\in I}F_n}$. Then
there is \emph{no} unital complete homomorphism from the source to the target. Indeed
by Lemma~\ref{lem:metric} the image partitions, padded to $4^{m_n}$ labels, have vanishing maximum cost on
unions of $H_n$ parts. The single fixed coordinate set of the target has at most
$m_{n-1}$ coordinates below $m_n$ for every $n\in I$, contradicting
Lemma~\ref{lem:sparse} for $q$.

For infinite $X\subseteq\{1,2,\ldots\}$ put $A_X=B_{\bigcup_{n\in X}F_n}$. If
$X\setminus Y$ is infinite the separation just proved applies to every pair of nonzero
intervals. If $X\subseteq^*Y$, the interval of $A_X$ fixing the finitely many bits from $X\setminus Y$ to
zero is isomorphic to $A_{X\cap Y}$. Indeed meeting with this cylinder is a complete
map from $A_{X\cap Y}$ onto the interval since the image is complete, hence closed,
and contains all restricted clopens on the indicated coordinates. It is injective
since finitely many flips of the extra bits cover the unit by translates of the
cylinder and fix its domain pointwise. By homogeneity the interval is isomorphic to
$A_X$. Inclusion into $A_Y$ now gives
\[
A_X\text{ embeds completely into }A_Y
  \quad\iff\quad A_X\preceq A_Y\quad\iff\quad X\subseteq^*Y .
\]
Mutual almost inclusion gives isomorphic algebras by the same finite-coordinate
argument. The reduction is continuous on $[\omega]^\omega$ when coding by the clopen
submeasure on the selected bits enumerated in increasing order. Each clopen value
depends locally on a finite initial segment of that enumeration. Coding a binary
sequence by choosing one of $2i,2i+1$ at each $i\ge1$ thus reduces eventual equality
continuously to isomorphism. Thus the forcing degrees and the isomorphism types under
complete embedding both contain a copy of $(\mathcal P(\omega)/\mathrm{Fin})^+$.

\smallskip\noindent\emph{Rigidity.}

Label the blocks by pairs $(s,t)$ of finite binary words, listing every pair
infinitely often. For each parameter $z\in2^\omega$ let $y_i$ be the binary test result at coordinate $i$ of the input $x\in T$.
Generate an output word, starting empty. At block $n$ labeled $(s,t)$, append $y|_{F_n}$ in order
exactly if $s$ is an initial segment of $z$ and $t$ is an initial segment of the word
already written. Otherwise skip this block. The empty pair is used infinitely often,
so every fixed number of output bits is reached by a uniform finite stage. Let $R_z$
be the closed algebra generated by the clopens $C^z_t$ specifying output prefix $t$.

This algebra is atomless. At each finite stage the possible transcripts form a
prefix-free family. Indeed a transcript either stays put or is extended by a whole
fixed-length block, and extensions of distinct earlier transcripts are incompatible.
Each transcript specifies the words on all unconditional blocks so far. Their union of
coordinates has unbounded norm, so the maximum cost in these finite transcript
partitions tends to zero. Each partition belongs to $R_z$ by prefix-freeness.

For fixed $t$ all sufficiently late decisions on blocks labeled $(\varnothing,t)$ read
the whole block on $C^z_t$ and skip it on the complement. On the reading side, the
restricted word partition belongs to the algebra. The preceding transcript determines
the location of the appended word. On the skipping side the restricted algebra lies in
the coordinate algebra omitting \emph{all} these late blocks simultaneously. Indeed
membership in the side is decided earlier, and inductively changing the skipped bits
leaves every later transcript unchanged. This holds first for restricted generators
and then by metric closure.

For incompatible words $t,t'$ the separation above now excludes complete homomorphisms
from any positive subinterval of $C^z_t$ to any positive subinterval of $C^z_{t'}$.
For $z\ne z'$ take an initial segment $s$ of $z$ which is not one of $z'$. All blocks
labeled $(s,\varnothing)$ are read unconditionally by $R_z$ and skipped by $R_{z'}$.
This proves the corresponding exclusion between parameters in both directions.

Finally let $H:R_z\res a\to R_z\res b$ be a unital complete homomorphism. At every
fixed word length the partition $H(a\wedge C^z_t)$ of $b$ agrees with $b\wedge C^z_t$.
A nonzero off-diagonal intersection would yield a forbidden homomorphism by meeting
the image with that intersection. Hence $H(a\wedge x)=b\wedge x$ on the generating
clopens, and by continuity on $R_z$. Taking $x=a$ gives $b\le a$, proving the
classification. Every Boolean automorphism preserves all joins by order, so $R_z$ is
rigid. In forcing terms its extension contains exactly one filter generic for $R_z$
over the ground model, since on any condition a name for such a filter gives precisely
the canonical homomorphism.

\emph{Common factor.} For the same starting $S$, all the $R_z$ contain the complete
algebra $A$ on the blocks labeled $(\varnothing,\varnothing)$. These blocks use
infinitely many coordinates, and their words can be located from the transcript. Thus
$A$ adds a real. For any $z$ choose a nonempty prefix $s$ of $z$. The bits on blocks
labeled $(s,\varnothing)$ are also read unconditionally by $R_z$ and give a real
outside the $A$-extension. Indeed if $p>0$ in $R_z$ forced agreement with an $A$-name,
below $p$ the Boolean value of each such bit would agree with some member of $A$. In
the ambient algebra, flipping that bit fixes $A$ pointwise and complements the bit, so $p$
and its flip are disjoint. Yet flips on sufficiently late coordinates move $p$ by
arbitrarily small distance, by clopen approximation and invariance. Hence the
transcript generic for $R_z$ has a proper intermediate real extension.
\end{proof}

The common factor in Theorem~\ref{thm:degree} explains why the preceding
argument alone does not give the basis bound. The next construction
will distinguish intervals by tests that can be found inside
\emph{any} common factor.

\section{A construction with ranks on selected cylinders}\label{sec:regions}

We now introduce two new mark systems. Both use a
selection of intervals made before choosing any point of the product.
We first give the selection in a form which also works when the levels
control only the size of a finite support.

\subsection{Reserving intervals}\label{sec:reserve}
Consider a finite list, each entry having a positive integer rank $k$,
price at least $e_k>0$ and a finite nonempty set $I$ of integer levels
in a fixed ray. Fix positive integers $s_k,t_k$, and put
\[
 S_0=0,\quad S_k=S_{k-1}+s_k,\qquad
 D_k=2^{k+2}(1+S_{k-1})(1+s_k)(1+t_k).
\]
Suppose that at each rank $k$ there are at most $s_k$ entries and each
has at least $D_k$ levels. Write $P$ for an upper bound on total price.
\begin{lemma}\label{lem:reserve}
Process the ranks in increasing order through any cutoff.
At step $k$ one can reserve an interval $[i,j)$ with $i,j\in I$ for
each rank-$k$ entry still present, attach some higher entries to
these intervals, and remove all the entries so treated, with the
following properties.
\begin{enumerate}
\item All reserved intervals are disjoint. After step $k$ their number
is at most $S_k$ and each remaining entry has at least $2^{-k}|I|$
levels outside their union.
\item If $s$ intervals are reserved at step $k$, every higher entry
attached at that step has at least $|I|/(2^ks)$ levels in its assigned
interval. Their total price over the step is at most $4P/t_k$.
\item For any $W$ distinguished levels specified in advance, at most
$4W/t_k$ of them are newly reserved at step $k$. With no distinguished
levels the price bound in the preceding item can be taken to be $P/t_k$.
\end{enumerate}
\end{lemma}
\begin{proof}
Here and below the initial number of distinguished levels may be zero. At step $k$ let
$R$ be the already reserved union and $s\le s_k$ the number of remaining rank-$k$
entries. Skip an empty step. For each such entry, some gap in the ray outside $R$
contains at least
\[
\frac{|I|}{2^{k-1}(1+S_{k-1})}\ \ge\ s(t_k+1)
\]
of its levels. Keep only those levels for the following selection. Choose $t_k+1$
points per entry, with the groups strictly successive in some order. To do so take the
set with earliest $(t_k+1)$-st point, use its first $t_k+1$ points and cut the other
sets after that point. Each loses at most $t_k+1$ points. Repeat.

For $1\le h\le t_k$ let $V_h$ be the union over the groups of the intervals from the
$h$-th point to the next, half-open on the right. All $V_h$ are disjoint and miss $R$.
A remaining higher-rank entry is exceptional for $h$ if
\[
|I\setminus(R\cup V_h)|<|I\setminus R|/2 .
\]
It is exceptional for at most one $h$. Hence some $h$ has exceptional price
$\le4P/t_k$ and at most $4W/t_k$ distinguished levels in $V_h$, by averaging the two
counts separately and discarding at most a quarter of the choices for each.

With no distinguished levels simply minimize exceptional price.
Reserve the intervals of this $V_h$. An exceptional entry has more than
$2^{-k}|I|$ levels in $V_h$, so one of the $s$ intervals works for the
attachment. All other higher entries retain the required fraction.
\end{proof}

\subsection{Local costs}
We now return to a binary product. Allowing the ranks to depend on
the branch requires that each hole be measured in its own cylinder.

Write $T=2^\omega$, $[u]$ for a prefix cylinder and $|u|$ for its level. Positions
start at zero, so a block of positions is $[i,j)$. A \emph{context} is a cylinder
$[u]$, and we work on its relative clopens. For $v$ extending $u$ and $j\ge |v|$, let
$P_{v,j}X$ be the union of the level-$j$ cylinders meeting $X\cap[v]$. Set
$P_{v,\infty}X=X\cap[v]$.

A level-$j$ set means a union of level-$j$ cylinders. Fix any sequence $(G_k)_{k\ge1}$
of clopens, called the regions of the ranks. Each $G_k$ is determined at a fixed level
$d_k$. Require $G_1=T$ and $G_k=T$ infinitely often. Empty regions are permitted. All
constants below are independent of the regions.

Start with $S_0=0$, $M_0=1$. At rank $k\ge1$ put
\[
W_k=16(1+S_{k-1}),\qquad
 e_k=2^{-k}/W_k,\qquad s_k=16/e_k,\qquad
 t_k=2^{k+10}.
\]

Choose $0<a_k\le 1/4$ with
\begin{equation}\label{eq:s1}
[2^{k+1}(1+S_k+M_{k-1})]^{a_k}\le2 .
\end{equation}
Then choose an integer $M_k>M_{k-1}$ with
\begin{equation}\label{eq:s2}
M_k(e_k/16)^{1/a_k}\ \ge\
 D_k.
\end{equation}
Here $S_{k-1}$ bounds the number of lower-rank marks in a list costing $<16$. We have
$W_k>16S_{k-1}$ and $W_ke_k\to0$. At any later rank $\ell>k$, \eqref{eq:s1} keeps the
price factor at most two when retaining at least the fraction $2^{-k}/(1+S_k+M_k)$ of
the levels.

For integer depth $p\ge1$ define costs $\nu^u_{k,p}$ in all contexts by downward
induction. At $k=p$ use cost zero for the empty set and infinity for every other set.
A rank-$k$ mark in $[u]$, $1\le k<p$, consists of a clopen $X\subseteq [u]\cap G_k$, a
finite set of levels $I\subseteq[\max(|u|,d_k),\infty)$, and a price $w$, with
\begin{equation}\label{eq:s3}
1\le |I|\le M_k,\qquad
       w\ge e_k(M_k/|I|)^{a_k}.
\end{equation}
For every $i<j$ in $I$ and $v$ extending $u$ of length $i$, there must be a level-$j$
set $H\subseteq[v]$ with
\begin{equation}\label{eq:s4}
H\cap X=\varnothing,\qquad \nu^v_{k+1,p}(H)>1.
\end{equation}
The cost $\nu^u_{k,p}$ is the infimum of total prices of finite lists of marks in this
context of ranks $k,\ldots,p-1$ covering the given set. It increases weakly with $k$.
Put $\nu_p^u=\nu^u_{1,p}$. For $p>1$ the rank-one singleton-level mark gives a common
upper bound $e_1 M_1^{a_1}$ for $\nu_p^u([u])$.

\emph{Projection.} A mark of rank $k$ in $[u]$ gives one in $[v]$ on $P_{v,j}X$ for
any extension $v$ of $u$, $j\ge|v|$, and nonempty $J\subseteq I\cap[|v|,j]$ at price
\begin{equation}\label{eq:s5}
w(|I|/|J|)^{a_k}.
\end{equation}
Indeed $j\ge d_k$ preserves the region constraint. A hole between retained levels is
tested in the very same context before and after projection, and the projection keeps
all coordinates determining it. By \eqref{eq:s2}, marks priced at most $16$ have at
least $D_k$ levels.

\begin{lemma}\label{lem:escape}
For a list of marks of price less than $16$ in $[u]$ the reservations
of Lemma~\ref{lem:reserve} can be used as follows. In every reserved
interval $[i,j)$, after any prefix at $i$ extending $u$, one can write
a word avoiding the corresponding mark and all attached marks
irrespective of continuation. In particular
\begin{equation}\label{eq:s6}
                   \nu_p^u([u])\ge16\qquad(u\in2^{<\omega},\ p\ge1).
\end{equation}
\end{lemma}
\begin{proof}
The bounds on counts and levels follow from \eqref{eq:s3} and
\eqref{eq:s2}. Suppose $s$ intervals are reserved at step $k$.
An attached mark of rank $\ell>k$ on $[i,j)$ can be projected
by \eqref{eq:s5} in the actual prefix $v$ at $i$ to level $j$
at a factor at most $(2^ks)^{a_\ell}\le2$ by \eqref{eq:s1}.
All these projections together cost at most $128/t_k<1$ in
$\nu^v_{k+1,p}$. Use a word in the hole \eqref{eq:s4} of the
rank-$k$ mark outside them. Processing all ranks, then filling the
reservations in spatial order with arbitrary bits in the gaps,
gives a point missing the list.
\end{proof}

Two consequences will be useful. First, a mark in $[v]$ is also valid, with the same
set, levels and price, in each ancestor context $[u]$. At a prefix incompatible with
$v$ use the whole prefix cylinder as a hole by \eqref{eq:s6}. This also gives
$\nu_p^u(X)\le\nu_p^v(X)$ for $X\subseteq[v]$.
Second, for fixed $v$ extending $u$, sufficiently small $\nu_p^u(X)$ implies
\begin{equation}\label{eq:s7}
\nu_p^v(X\cap[v])\le 2\nu_p^u(X),
\end{equation}
uniformly in $p$. Indeed choose $K$ so $D_k>2|v|$ for $k\ge K$. Below a total price
bound smaller than $16$ and all $e_k$ for $k<K$, every mark can be projected to $[v]$
keeping at least half its levels. Take infima.

\subsection{Completion}

Pass along one subsequence of depths on which $\nu_p^u(X)$ converges for every context
and clopen, and write $\nu^u$ for the limits. This uses countability and the common
upper bound. Write $\nu=\nu^\varnothing$. Inequalities \eqref{eq:s6}, \eqref{eq:s7}
and the comparison with ancestor contexts persist. In particular every nonempty clopen
has positive cost, by applying \eqref{eq:s7} to a cylinder it contains.

\begin{proposition}\label{pr:local}
The limit $\nu$ is exhaustive. Its completion is atomless, and the local costs extend
continuously to the corresponding intervals.
\end{proposition}
\begin{proof}
Here are the exhaustivity details for the variable regions. In a context $[u]$,
$|u|=m$, suppose $E$ is determined at $n>m$ and $\nu^u(E)<2$. There are relative
level-$l$ clopens $C_l$ for $m<l\le n$ with
\begin{equation}\label{eq:s8}
\operatorname{int}_j E\subseteq \bigcup_{m<l\le j} C_l
 \quad(m<j\le n),\qquad \sum_{m<l\le n}\nu^u(C_l)\le4,
\end{equation}
where the interior denotes the union of level-$j$ cylinders contained in $E$.

At sufficiently large chosen depths take a cover of cost $<2$. For each mark let $l$
be the first level with $|I\cap[m,l]|\ge |I|/2$. Then $l>m$ by \eqref{eq:s2}. If $l\le
n$ project to $l$ keeping those levels, and let $C_l$ collect the projections with
this $l$. The total cost is $<4$. A length-$j$ cylinder inside $E$ missed by the first
$j$ levels of projections must be covered by marks with $l>j$. Projecting these into
that cylinder with right endpoint infinity retains at least half their levels and
covers its unit for $<4$, violating \eqref{eq:s6}. Pass to a further subsequence with
the finitely many choices $C_l$ fixed. This proves \eqref{eq:s8}.

If relative clopens $F_i$ have all finite initial unions of cost $\le1$, for every
$\eta>0$ there is a relative clopen $C$ of cost $\le4$ with $\nu^u(F_i\setminus
C)\le\eta$ for every $i$. Apply \eqref{eq:s8} to the initial unions with terminal
levels tending to infinity. Pass diagonally to choices constant at each fixed level.
Their sum of costs is $\le4$, and each $F_i$ is covered already up to any level $j>m$
determining it. Truncate with tail sum at most $\eta$.

Let $(E_i)$ be disjoint clopens of $T$. Given a starting level $m$ and $\eta>0$, we
can find a level $n>m$ and a level-$n$ set $X$ having a hole of limiting cost $>1$ in
\emph{each} length-$m$ context, with $\limsup_i\nu(E_i\setminus X)\le\eta$. In $[u]$
use $F_i=E_i\cap[u]$. If an initial union costs $>1$ under $\nu^u$, take it as the
hole, disjoint from all subsequent $E_i$. Otherwise take the complement in $[u]$ of
the approximant just obtained with error $\eta/2^m$. This hole costs at least $16-4$
in $[u]$. Take $n$ determining all holes and $X$ the complement of their union. The
ancestor comparison bounds the global errors by the sum of the context errors.

Now take an arbitrarily large $k$ with $G_k=T$. Start at $m_0\ge d_k$, and iterate
this step $M_k-1$ times on consecutive blocks with total error at most $\eta$. The
intersection of the resulting sets has holes between consecutive levels, hence between
all pairs of the $M_k$ levels. The finitely many strict inequalities persist
eventually at the chosen depths, also for the larger next-stage costs. Thus this
intersection has a rank-$k$ mark of price $e_k$. We obtain $\limsup_i\nu(E_i)\le
e_k+\eta$, proving exhaustivity.

Lemma~\ref{lem:metric} gives a separable complete Boolean algebra $B$ with strictly
positive continuous submeasure $\nu$. Each context cost $\nu^u$ extends continuously
to the interval at $[u]$ by \eqref{eq:s7}, since the cost difference is bounded by the
cost of symmetric difference. Both comparisons remain valid. In particular
\begin{equation}\label{eq:s9}
b\longmapsto \nu^u(b\wedge[u])
\end{equation}
is continuous on $B$.

To see atomlessness, prescribing the next bit in any context costs at least two there
at each finite depth. A cover of price $<2$ could be projected to the prescribed
child, losing at most one level per mark, in violation of \eqref{eq:s6}. Thus a
sufficiently long cylinder has a rank-$k$ mark of price $e_k$ for each fixed
unconditional rank $k$, using $M_k$ successive levels starting at $d_k$ and the
opposite bit for the holes. Cylinder partitions have vanishing maximum cost, as
required.
\end{proof}

\section{Simple algebras and minimal extensions}\label{sec:simple}
To detect the presence of a rank $n$ we use a union of intersections.
A single intersection can be defeated by a lower-rank mark. Several
disjoint runs of tests allow us to keep one run free of all reservations
made for lower ranks. The starting levels of the tests will be chosen
recursively when we pass to an arbitrary common factor.

\subsection{The test for one rank}

Fix $n$. A window consists of $M_n$ consecutive nonempty finite blocks $[i,j)$, with
one clopen test $U$ per block, determined at its end $j$. Take $W_n$ successive
disjoint windows and put
\begin{equation}\label{eq:s10}
Z=\bigcup_{\text{windows }w}\ \bigcap_{b\in w} U_b.
\end{equation}
The blocks can have arbitrary lengths. Test results may depend on the entire prefix up
to the end of the block.

\begin{lemma}[Upper estimate]\label{lem:up}
Suppose every block $[i,j)$ has
$\nu^v([v]\setminus U_b)>1$ for every length-$i$ prefix $v$. If $C$ is a cylinder
inside $G_n$ and the windows start at or after $d_n$, then
\begin{equation}\label{eq:s11}
\nu(C\cap Z)\le 2^{-n}.
\end{equation}
\end{lemma}
\begin{proof}
Indeed for each window use all $M_n$ starting levels as $I$. The complements of its
tests give the holes in \eqref{eq:s4} at all sufficiently large chosen depths. The
conjunction restricted to $C$ is marked for $e_n$. Sum over the windows.
\end{proof}

\begin{lemma}[Lower estimate]\label{lem:low}
Suppose $\nu^v([v]\cap U_b)>1$ for every corresponding prefix. If $C$ is a clopen
disjoint from $G_n$, determined at or before the start of the windows, then
\begin{equation}\label{eq:s12}
\nu(C\cap Z)\ge \min(1/4,\nu(C)/2).
\end{equation}
\end{lemma}
\begin{proof}
Work at a chosen depth $p>n$ where all test inequalities hold for $\nu_p^v$. For this
depth write $\nu_p=\nu_p^\varnothing$. Let $m$ be the first starting level. If a cover
costs less than the proposed bound with $\nu_p$ in place of $\nu$, project those marks
with at least half their levels in $[0,m]$ to level $m$. Their price is $<\nu_p(C)$,
so some length-$m$ prefix $u$ in $C$ misses them. Project the rest into $[u]$,
retaining the levels at least $m$. This gives a cover of $[u]\cap Z$ of total price
$<1/2$. All rank-$n$ sets are empty there. Discard them.

Apply Lemmas~\ref{lem:reserve} and~\ref{lem:escape} in $[u]$ through rank $n-1$,
distinguishing the $W_n$ window starts. At most $W_n\sum_{k<n}4/t_k<W_n/8$ starts are
in reserved intervals. Each reservation can meet at most one further window whose
start is outside it, since such a window contains the reservation's left endpoint.
There are $\le S_{n-1}<W_n/16$ reservations, so some window is untouched.

In the complement of the reservations, cut also at the boundaries of the untouched
window's $M_n$ blocks. There are at most $S_{n-1}+M_n+3$ resulting nonempty gaps,
including the test blocks and the final tail. Each remaining mark has rank $\ell>n$
and at least $2^{-(n-1)}|I|$ levels outside the reservations. Assign it to a gap
$[i,j)$ containing at least
\[
\frac{|I|}{2^{n-1}(S_{n-1}+M_n+3)}
\]
of its levels. Since $2^{n-1}(S_{n-1}+M_n+3)\le 2^{\ell+1}(1+S_\ell+M_{\ell-1})$,
\eqref{eq:s1} and \eqref{eq:s5} let us project it in that gap after any actual prefix
at $i$ at a price factor at most two. The projected price in each gap is therefore
$<1$.

Fill reservations and gaps in spatial order. In each gap avoid its assigned
projections while passing the test if there is one. The test has cost $>1$ in the
current context, and an untested gap allows the whole cylinder of cost at least $16$.
Both the projections and the test on a finite gap are determined by its end. In the
last infinite gap choose a whole continuation. Use Lemma~\ref{lem:escape} on reserved
intervals. The resulting point passes every test of the untouched window and escapes
the cover. Passing to the limit proves \eqref{eq:s12}.
\end{proof}

\subsection{Tests inside a common factor}
A test must have large complement in every current cylinder on one
side and be large itself in every current cylinder on the other.
The following use of the Borsuk--Ulam theorem allows us to impose
these requirements simultaneously, without any independence hypothesis.

\begin{lemma}[Simultaneous bisection]\label{lem:bisect}
If $A$ is an atomless Maharam algebra and $f_1,\ldots,f_d:A\to\mathbb R$ are
continuous in its submeasure metric, some $a\in A$ satisfies
\begin{equation}\label{eq:s13}
f_i(a)=f_i(1-a)\qquad(1\le i\le d).
\end{equation}
\end{lemma}
\begin{proof}
First make a continuous increasing path $h:[0,1]\to A$ from zero to one. Take ordered
finite partitions of the unit refining one another with consecutive children, at least
two per parent, and maximum cost tending to zero. Use Lemma~\ref{lem:partition},
subdividing further if necessary. Model each subdivision by equal subintervals within
its parent interval. At each endpoint set $h$ equal to the join of the preceding
parts. The assignments agree on old endpoints and are uniformly continuous on this
dense set. Indeed endpoints closer than the shortest interval at a fixed stage differ
by parts inside at most two cells of that stage. Extend by completeness.

For $x\in S^d\subset\mathbb R^{d+1}$ set $t_0=0$, $t_{i+1}=t_i+x_i^2$ for $0\le i\le
d$. Let $a(x)$ be the join of $h(t_{i+1})\setminus h(t_i)$ for $x_i>0$. This is
continuous, since pieces shrink to zero when their index changes sign, and
$a(-x)=1-a(x)$. Apply Borsuk--Ulam to $(f_i(a(x)))_{i=1}^d$.
\end{proof}

\begin{lemma}[Separation]\label{lem:separate}
Consider two instances $B,B'$ of Section~\ref{sec:regions}, using the same numerical
parameters. They may be the same algebra. Suppose cylinders $D,D'$ satisfy
\begin{equation}\label{eq:s14}
D\subseteq G_n,\qquad D'\cap G'_n=\varnothing
       \quad\text{for infinitely many common } n.
\end{equation}
For any $0<p_0\le D$ and $0<q_0\le D'$ there is no nonzero atomless complete Boolean
algebra $A$ with unital complete embeddings
\[
F:A\to B\res p_0,\qquad
                 F':A\to B'\res q_0 .
\]
\end{lemma}
\begin{proof}
Suppose otherwise. Equip $A$ with the submeasure pulled back by $F$. Then $A$ is
Maharam and $F'$ is continuous by Lemma~\ref{lem:metric}.

Put $\delta=\min(1,\nu'(q_0))/32$. Choose a clopen $C'\subseteq D'$ within $\delta$ of
$q_0$. For each $n$ in \eqref{eq:s14} we construct \eqref{eq:s10} in parallel,
starting beyond $d_n$, $d'_n$ and the determining levels of $D,D',C'$. There are
$N=W_nM_n$ blocks.

At a current level $i$, use \eqref{eq:s13} on the following finite list of functions
of $a\in A$, for every $v\in2^i$,
\[
\nu^v([v]\wedge F(a)),\qquad
             (\nu')^v([v]\wedge F'(a)).
\]
They are continuous by \eqref{eq:s9}. Call the resulting element $a_b$. In $B$ the
complement of $F(a_b)$ costs at least eight in each current context. Indeed it
contains $F(1-a_b)$, whose context cost equals that of $F(a_b)$. Thus the cost of the
complement is at least that of $F(a_b)$, and the two costs sum to at least sixteen. In
$B'$ put $Y'_b=(1-q_0)\vee F'(a_b)$. This costs at least eight in every current
context by the same argument applied to its complement.

Approximate $F(a_b)$ and $Y'_b$ by clopens $U_b,U'_b$ with respective global errors
below $2^{-n}/N$ and $\delta/N$, sufficiently closely to keep all the indicated
context costs of the first complement and the second test $>1$. This is possible by
\eqref{eq:s9}. Choose a common finite end level $j>i$ determining both clopens.
Continue from $j$. Only the number of blocks was fixed in advance.

Let $a^{(n)}$ be \eqref{eq:s10} evaluated on the $a_b$ in $A$, and let $Z,Z'$ denote
\eqref{eq:s10} on the two clopen lists. The error of a Boolean expression of this form
is bounded by the sum of the individual errors. In the first algebra $F(a^{(n)})\le
D$, and in the second, meeting the expression in the $Y'_b$ with $q_0$ gives exactly
$F'(a^{(n)})$. Thus Lemmas~\ref{lem:up} and~\ref{lem:low} give
\[
\nu(F(a^{(n)}))\le 2^{1-n},\qquad
 \nu'(F'(a^{(n)}))\ge\min(1/4,\nu'(C')/2)-2\delta\ge6\delta .
\]
Here $\nu'(C')\ge \nu'(q_0)-\delta\ge31\delta$. The two errors on the right come from
the second list of tests and the replacement of $q_0$ by $C'$. Letting $n$ tend to
infinity in \eqref{eq:s14} contradicts continuity of $F'$ on $A$.
\end{proof}

\subsection{Simplicity and minimality}

\begin{proof}[Proof of Theorem~\ref{thm:S}]
List pairs $(\sigma_n,\tau_n)$ of finite binary strings so that each pair occurs
infinitely often and the first pair consists of two empty strings. For $z\in2^\omega$
use the regions
\[
G_n(z)=
           \begin{cases}
             [\tau_n]&\text{if }\sigma_n\text{ is a prefix of }z,\\
             \varnothing&\text{otherwise},
           \end{cases}
       \qquad d_n=|\tau_n|.
\]
Take any allowed subsequential limit for each $z$ and call the completion $B_z$.

For different parameters, choose $s$ that is a prefix of one and not the other. The
indices labeled $(s,\varnothing)$ give \eqref{eq:s14} with both cylinders equal to the
full space. Lemma~\ref{lem:separate} separates the two algebras. Within one algebra,
for incompatible words $t,t'$ use the indices labeled $(\varnothing,t)$ to separate
$[t]$ from $[t']$.

Let $A$ be an atomless complete subalgebra of the interval at $b>0$ in $B_z$. For
$x\le b$ write $\pi(x)$ for the least element of $A$ above $x$. At a fixed level the
elements $x_t=b\wedge[t]$ partition $b$. The $\pi(x_t)$ are pairwise disjoint. Indeed
if $c=\pi(x_t)\wedge\pi(x_{t'})>0$ for distinct words, the algebra $A\res c$ embeds
completely into the intervals at $c\wedge x_t$ and $c\wedge x_{t'}$ by meeting with
the respective pieces. Each map is injective because every positive element of $A$
below $\pi(x)$ meets $x$. This contradicts the separation lemma. Since the $\pi(x_t)$
are disjoint and majorize a partition of $b$, we get
$x_t=\pi(x_t)\in A$ for every $t$. The restricted clopens are dense, and a complete
subalgebra is closed by taking Boolean liminfs of subsequences with summable
approximation errors. Thus $A=B_z\res b$.

The same separation implies rigidity directly. If an automorphism of an interval moves
a restricted cylinder, then at that level a nonzero part of some restricted cylinder
is carried into a disjoint one. The two isomorphic intervals contradict the separation
lemma. An automorphism fixing every cylinder fixes the complete algebra they generate.

The clopen submeasures of a family as in the theorem can even be parametrized
continuously by Cantor space. At every depth $p>1$ the vector of all $\nu_p^u(X)$
depends only on finitely many region choices, so is locally constant in $z$. In the
compact countable product of the bounded cost ranges, choose a cluster point of these
vectors Borelly. For instance, fix successive refining finite Borel partitions of mesh
tending to zero. At each step choose the first subcell visited infinitely often by the
sequence. This is a Borel test, and the nested closures specify a subsequential limit.
The resulting Borel map is continuous on a comeager subspace by the Baire property
applied to a countable base. Restrict to a Cantor set in that subspace. Distinct
parameters there still satisfy \eqref{eq:s14}, so their clopen codes are distinct.
\end{proof}

\begin{corollary}\label{cor:min}Each $B_z$ gives a $\sigma$-linked Suslin forcing
adding a minimal real. Every new subset of a ground-model ordinal generates the
extension.\end{corollary}
\begin{proof}
In forcing terms, the branch $r$ coded by the binary cylinders is new by the
small-cylinder estimate and generates the extension. More explicitly, every element is
a Boolean liminf of clopens, and membership in a ground-model countable join is
decided by whether the generic filter meets the family. Thus the filter is recovered
from $r$.

If $b$ forces that a name for a subset of a ground-model ordinal is new, the complete
subalgebra generated below $b$ by its membership values is atomless. An atom would
decide all memberships and hence force equality to a ground-model set. By simplicity
the subalgebra is the whole interval. Because ccc reduces all joins to countable ones,
every element of the interval is given by a ground-model well-founded expression in
the membership values using complements and countable joins. Evaluating these
expressions on the new set recovers the generic filter. In particular every new real
in $V[r]$ generates $V[r]$, proving minimality.

Section~\ref{sec:forcing} supplies the presentation. These forcings are bounding and
add no random real. Indeed a random real would give an atomless complete measure
subalgebra on an interval, which by simplicity would be the entire interval. An
atomless probability algebra has a proper atomless complete subalgebra, for instance
by forming an equal binary splitting tree, keeping every second bit and taking the
metric closure. The omitted first bit is independent of this algebra and has
probability $1/2$.
\end{proof}

\subsection{Counting the members of a basis}
\begin{proof}[Proof of Theorem~\ref{thm:B}]
Fix an atomless ccc forcing $P$, identified with its Boolean completion. For every $z$
such that even one condition in $B_z$ forces the existence of a $V$-generic filter for
$P$, Section~\ref{sec:forcing} gives $p_z>0$ in $P$ with $P\res p_z$ embedding
completely into an interval of $B_z$. The $p_z$ are pairwise disjoint. A positive
intersection would give a common atomless factor by restricting both maps,
contradicting Theorem~\ref{thm:S}. Hence $P$ works for only countably many $z$.

A family covering all the $B_z$ must therefore have size at least $\cc$, including
when the continuum is singular. For atomless Suslin ccc forcing the matching upper
bound follows by taking all presentations, since analytic domains, orders and
incompatibility relations have real codes. For the class of all atomless Maharam
forcings, choose inside any member the closed algebra generated by a sequence of
finite partitions with maximum costs tending to zero, as in Lemma~\ref{lem:bisect}.
This is an atomless separable complete subalgebra. The separable algebras have at most
$\cc$ isomorphism types, since the countable dense Boolean algebra and its submeasure
determine the completion. This proves both equalities.
\end{proof}

\section{Thin sets on arbitrary products}\label{sec:product}

To pass to higher density we replace a prefix at a fixed level by
an arbitrary partial assignment with a bound on its domain. We need
large domains for the rank argument, but a restriction preventing an
infinite sequence of successive assignments at a fixed bound. This is
the role of compactness in the next definition.

\subsection{Finite supports and holes}\label{sec:trimming}

Let $\Gamma$ be an infinite set and $\mathcal K\subseteq [\Gamma]^{<\omega}$ a compact
hereditary family in $2^\Gamma$ containing all singletons. Let $\|U\|$ be the minimum
number of its members needed to cover $U$, with $\|\varnothing\|=0$. This is monotone
and subadditive. For each integer $h$, the sets with $\|U\|\le h$ form a compact
family of finite sets, by taking unions of $h$ members. In particular no infinite
strictly increasing sequence of such sets exists.

Work with clopens of $T=2^\Gamma$. A support is a finite coordinate set determining
the clopen. Write $P_F X$ for the least superset determined by $F$. For a partial word
$u$ on $U$ put $X_u=\{x:x[u]\in X\}$, where $x[u]$ overwrites $x$ on $U$ with $u$.
This is a clopen on the full space, ignoring $U$. Put $g(i)=2^{10i+10}$ for integer
levels $i\ge1$. We choose this rapid growth so that even after fixing polynomially
many additional coordinates the combined assignment fits the next bound.

Choose the parameters recursively. Start with $B_1=16$, $S_0=0$, $M_0=1$. At each rank $k\ge1$ put
\[
e_k=2^{-k},\qquad s_k=B_k/e_k,\qquad
 t_k=16B_k.
\]
Use $S_k,D_k$ from Section~\ref{sec:reserve}. Choose $0<a_k\le1/4$ so that
$(2^{k+2}S_k)^{a_k}\le2$, then an integer $M_k>M_{k-1}$ so large that
\begin{equation}\label{eq:h1}
M_k(e_k/B_k)^{1/a_k}\ge D_k,\qquad
 B_{k+1}:=2^{k+8}M_k>B_k.
\end{equation}
At depth $p\ge1$ start with $\nu_{p,p}$ infinite on nonempty clopens and zero at the
empty set. Descend through $1\le k<p$. A rank-$k$ mark consists of a clopen $X$,
levels $I\subseteq\{1,2,\ldots\}$, nested finite sets $(F_j)_{j\in I}$ increasing by
inclusion with $|F_j|\le j$, and a price $w$ with
\begin{equation}\label{eq:h2}
1\le |I|\le M_k,\qquad
                  w\ge e_k(M_k/|I|)^{a_k}.
\end{equation}
For $i<j$ in $I$ and any word $u$ on $U$ with $\|U\|\le g(i)$ require
\begin{equation}\label{eq:h3}
\nu_{k+1,p}\big((T\setminus P_{F_j}X)_u\big)>1.
\end{equation}
The cost $\nu_{k,p}$ is the infimum of total prices of finite covers by marks of ranks
$k,\ldots,p-1$. It increases weakly with $k$. We keep ranks in the lists. A mark of
price $\le B_k$ has $|I|\ge D_k$.

\emph{Trimming.} For nonempty $J\subseteq I$ the set $X$ or $P_{F_{\max J}}X$ can be
used with levels $J$ and price $w(|I|/|J|)^{a_k}$, by nesting. Moreover for any
$\|U\|\le g(\min J)$ we may apply the substitution $u$ to either of these sets,
keeping every other member of $J$ starting with the first, and using the supports
$F_j\setminus U$. Use the same price formula with the actual retained count. Indeed
for retained $i<j$ there is an intermediate $i'\in J$. For a further assignment on $V$
of norm $\le g(i)$ the combined assignment has norm $\le 2g(i)\le g(i')$, with $u$
taking precedence. The original hole at $i',j$ after this assignment is contained in
the required hole, since projection of the substituted set on $F_j\setminus U$ is
contained in $(P_{F_j}X)_u$. In particular selecting at least a quarter of the levels
and then alternating costs a factor $\le8^{a_k}\le2$.

\subsection{Unit estimates}\label{sec:unit}

\begin{lemma}\label{lem:highfloor}
For every depth $p$ the unit satisfies
\begin{equation}\label{eq:h4}
\nu_{r,p}(T)\ge B_r\qquad(1\le r\le p).
\end{equation}
\end{lemma}
\begin{proof}
Consider a list of ranks at least $r$ of total price less than $B_r$.
The lower bounds $B_k$ are increasing, so its counts and level sets satisfy
Lemma~\ref{lem:reserve}. Process all ranks with no distinguished levels.
If $s$ intervals are reserved at step $k$, the attached higher marks cost
in total at most $B_r/t_k\le1/16$, and each has at least $|I|/(2^ks)$
levels in its assigned interval.

Now visit the reservations in increasing \emph{level} order. At $[i,j)$ let $u$ be the
assignment already made, on $U$. We will maintain $|U|\le g(i)$. For each higher mark
attached here, of rank $\ell>k$, trim to its levels in $[i,j)$, project onto the
support at the last of these, and substitute $u$, alternating as in
Section~\ref{sec:trimming}. The price factor is at most $(2^{k+1}s)^{a_\ell}\le2$.
Thus the resulting sets have total price at most $1/8$ for $\nu_{k+1,p}$. Choose a
point outside them in the hole \eqref{eq:h3} of the rank-$k$ mark for $i,j,u$. Extend
the assignment by its values on all still free coordinates determining these
projections and this hole. Every continuation now misses the attached marks.

The hole needs at most $j$ coordinates and each projection at most $j$. There are at
most $j$ projections. Indeed each projected mark has price below one, so its retained
count is at least $D_\ell\ge 1/e_\ell$, yet at most $j$. Thus each costs at least
$1/j$. Earlier reservations ending at or before level $i$ number at most $i$ and have
used at most $i(i+i^2)\le g(i)$ coordinates. This verifies the assignment bound.
Completing the final assignment arbitrarily proves \eqref{eq:h4}.
\end{proof}

For $k<p$, a singleton-level mark gives the upper bound $e_k M_k^{a_k}$ on the unit.
Take $\nu_k=\lim_{p\to\mathcal U}\nu_{k,p}$ on clopens for a free ultrafilter, and
$\nu=\nu_1$. For any fixed $d$, substitution of a word on at most $d$ coordinates
multiplies sufficiently small costs by at most two, uniformly at every depth and for
each rank cutoff. In fact for $g(m)\ge d$ we need only discard levels below $m$ and
alternate. Sufficiently cheap covers use only ranks with $D_\ell\ge 2m$. For $\|U\|\le
g(1)$ there is no need to discard initial levels, so
\begin{equation}\label{eq:h5}
\nu_{k,p}(X_u)\le 2\nu_{k,p}(X)
           \quad\text{and}\quad \nu_k(X_u)\le2\nu_k(X).
\end{equation}
In particular, substituting a word $u$ on a member of $\mathcal K$
in its own cylinder gives $T$, so $\nu([u])\ge8$.

\subsection{Changing the coordinates of a cover}

Two transfer estimates will allow the supports in a sequence of covers to move. A
coordinate permutation acts by sending a condition on $\gamma$ to the same condition
on $\pi(\gamma)$.

\begin{lemma}[Permutation estimate]\label{lem:perm}
Suppose $\pi$ and $\pi^{-1}$ each send any member of $\mathcal K$ into a union of at most three members. Then
\begin{equation}\label{eq:h6}
\nu_{k,p}(\pi X)\le 2\nu_{k,p}(X).
\end{equation}
\end{lemma}
\begin{proof}
We prove this simultaneously for all such permutations, by descending induction in $k$,
trivially at $p$. To transport a rank-$k$ mark keep every sixteenth level starting
with the first, using $\pi F_j$. This costs a factor at most $16^{a_k}\le2$. It
remains to prove \eqref{eq:h3} for a retained pair $i<j$.

Fix $\|U\|\le g(i)$ and put $H=(T\setminus P_{\pi F_j}\pi X)_u$. Suppose $H$ has a
cover by ranks $\ge k+1$ of total price $<2$. Use eight disjoint intervals $[m,l)$
between successive original levels strictly after $i$ and at or before $j$. We show
that on each interval the covering marks with \emph{more than half} their levels in it
cost $>1/4$. These lists are disjoint.

Project the marks with at least a quarter of their levels below $m$ to the supports at
their last such levels. These projections cost $<4$ and use at most $4m^2$ coordinates
altogether. As in Section~\ref{sec:unit}, a projected mark supported at a level $\le
m$ with price $<4$ costs at least $1/m$. Fix a word $v$ on the union $V$ of these
supports outside all projections by \eqref{eq:h4}. With $u$ taking precedence over
$v$, the assignment on $U\cup V$ pulls back under $\pi$ to norm at most
$3(g(i)+4m^2)\le g(m)$. By \eqref{eq:h3} for $m,l$ and the inductive bound for
$\pi^{-1}$, the set
\[
L=((T\setminus P_{\pi F_l}\pi X)_u)_v
\]
has $\nu_{k+1,p}$ cost $>1/2$. It lies in $H_v$ and uses at most $l$ coordinates.

If the marks with more than half their levels in $[m,l)$ have total price $\le1/4$,
trim to these levels, project as in Section~\ref{sec:unit} and substitute $v$. Their
new price is at most $1/2$, so a point of $L$ escapes them. Extend $v$ on the supports
of $L$ and these projections accordingly. The total number of coordinates fixed is at
most $4m^2+l+l^2\le g(l)$. Every mark still to consider has at least a quarter of its
levels at or above $l$. Substitution of the enlarged assignment after trimming to
those levels gives a cover of $T$ of cost $<4$, contradicting \eqref{eq:h4}. Thus each
of the eight intervals requires price $>1/4$, a contradiction. This proves
\eqref{eq:h3} for the transported mark. Higher marks were already handled by
induction, proving \eqref{eq:h6}.
\end{proof}

\begin{lemma}[Identification estimate]\label{lem:identify}
Let $L\ge1$. In a rank-$k$ mark with all levels $>L$, replace each input bit
$x_\gamma$ by $x_{f(\gamma)}$, where $f:\Gamma\to\Gamma$ is the identity except on a
finite set, and the union $D$ of the changed indices and their images has size $\le
8L^2$. The resulting set $Y$ has a rank-$k$ mark of price $\le2w$. The map $f$ need
not be injective.
\end{lemma}
\begin{proof}
Keep every sixteenth level and use $f[F_j]$ as supports. For a retained pair $i<j$ and
$\|U\|\le g(i)$, suppose $H=(T\setminus P_{f[F_j]}Y)_u$ has a cover of price $<2$ by
ranks $\ge k+1$. Use the same eight intervals $[m,l)$ as above. In each interval's
argument include $D$ in the domain $V$ of the assignment avoiding the early
projections. This gives $|V|\le4m^2+8L^2\le 12m^2$. After overwriting first by $v$,
then by $u$, and then reading coordinate $\gamma$ at $f(\gamma)$, the resulting input
is the original input overwritten on $U\cup V$ by a fixed word $w_0$, since $V$
includes $D$. This domain has norm at most $g(i)+12m^2\le g(m)$.

Now $((T\setminus P_{f[F_l]}Y)_u)_v$ has cost $>1$ because it contains $(T\setminus
P_{F_l}X)_{w_0}$ by \eqref{eq:h3} for $m,l$. Indeed the input map sends membership in
$P_{f[F_l]}Y$ into membership in $P_{F_l}X$. This supplies the set inside $H_v$ needed
in the preceding argument, on at most $l$ coordinates. The bound on the enlarged
assignment is now $12m^2+l+l^2\le g(l)$. Again each interval costs $>1/4$, a
contradiction. This proof uses no restriction on how $f$ interacts with $\mathcal K$.
\end{proof}

\subsection{Approximation with moving supports}

For a countable product with prefix levels, finitely many possibilities
at a fixed level made the diagonal argument in Section~\ref{sec:alph}
possible. A bound on support size gives finitely many truth tables but
the supports can move. We use a permutation to bring the early part
of a cover onto a fixed representative. For the error estimate the
permutation could move the very set being approximated. Identifying
coordinates instead will keep that set fixed.

\begin{lemma}\label{lem:moving}
Suppose $(E_i)$ are clopens with $\nu(\bigcup_{i\le n}E_i)\le1$ for every $n$. For
every $\eta>0$ there is a clopen $C$ with
\begin{equation}\label{eq:h7}
\nu(C)\le8,\qquad \nu(E_i\setminus C)\le\eta
                              \quad\text{for all }i.
\end{equation}
\end{lemma}
\begin{proof}
Use pairs $(n,p)$ with the iterated ultrafilter, first taking the depth limit in $p$
with $n$ fixed, then the limit in $n$. On a set in this ultrafilter take a finite
cover of the initial union at depth $p$ of price $<2$. For each mark let $l$ be the
first level at which at least half its levels have been reached. Project to $F_l$
retaining those levels at or below $l$. Let $C_l$ be the union of the projections for
this $l$, and $b_l$ the total \emph{original} price of the corresponding marks. We
suppress dependence on $(n,p)$. The projections cost at most $2b_l$.

For any $j\ge1$ the union $C_{\le j}$ uses at most $4j^2$ coordinates, taking the
union of the indicated supports, by the count in Lemma~\ref{lem:perm}. If $i\le n$ and
$E_i$ has a support of size $\le j$, then
\begin{equation}\label{eq:h8}
E_i\subseteq C_{\le j}.
\end{equation}
Otherwise fix a point witnessing failure on the supports of $E_i$ and $C_{\le j}$.
This fixes at most $j+4j^2\le g(j)$ coordinates. The remaining marks with $l>j$ have
at least half their levels above $j$, so trimming and substituting gives a cover of
$T$ of price $<4$, contradicting \eqref{eq:h4}.

The iterated limits $\bar b_l$ have sum at most two by the bounds on finite partial
sums. Fix $L\ge1$ with $\sum_{l>L}\bar b_l<\eta/4$. Form a second union $A$ by taking
\emph{all} marks with at least a quarter of their levels $\le L$ and projecting to the
support at their last such level. The price is $<4$ and the support size at most
$4L^2$. List the support of $A$ without repetitions. On an ultrafilter-large set the
length, truth table and membership in $\mathcal K$ of every subset of this list are
constant, since the length is bounded by $4L^2$. Separate out the positions that are
constant almost everywhere, possibly none. Every other position avoids each fixed
finite set almost everywhere. Choose one representative list from this large set with
the constant entries in place, and let $C$ be its clopen.

Almost everywhere the varying entries avoid the representative list. Swapping them
with their respective representatives, fixing the rest, sends $A$ to $C$. This
permutation satisfies \eqref{eq:h6}. Indeed split any member of $\mathcal K$ into the
fixed part and the two parts on the exchanged lists. The image of each part is in
$\mathcal K$ by heredity and equality of the recorded patterns. Thus $\nu_{1,p}(C)\le
2\nu_{1,p}(A)\le8$. Passing to the iterated limit gives the first bound in
\eqref{eq:h7}.

Fix $i$ and $j>L$ at least the size of a support of $E_i$. For $n\ge i$ we have a
cover of $E_i$ by $A$ together with the median projections for those marks with
$L<l\le j$ and \emph{less} than a quarter of their levels $\le L$. Indeed in case of
failure, fix a witnessing point on the supports of $E_i$, $A$ and the indicated
projections, using at most $j+8j^2\le g(j)$ coordinates. The remaining marks have
medians $>j$, giving the same contradiction as for \eqref{eq:h8}. For each of the
indicated projections we can retain just the levels in $(L,l]$, which still number at
least a quarter of the original count.

Almost everywhere the varying entries in the support of $A$ avoid the support of
$E_i$. Replace each varying entry by its representative, leaving all other inputs
fixed. This identification leaves $E_i$ unchanged and takes $A$ to $C$. It moves,
counting both endpoints, at most $8L^2$ coordinates. By Lemma~\ref{lem:identify} the
transported median projections cost at most $4\sum_{L<l\le j}b_l$ in total, including
trimming. Hence
\[
\nu(E_i\setminus C)\le4\sum_{L<l\le j}\bar b_l<\eta .
\]
Here the upper endpoint $j$ was fixed before taking the limit. This proves \eqref{eq:h7}.
\end{proof}

\subsection{Exhaustivity}

\begin{proposition}\label{pr:exh}
The clopen submeasure $\nu$ on $2^\Gamma$ is exhaustive and strictly positive.
\end{proposition}
\begin{proof}
Let $E_i$ be disjoint clopens. For each word $u$ on a finite $U$ and each $\delta>0$
there is a clopen $H_u$ ignoring $U$, with
\begin{equation}\label{eq:h9}
\nu(H_u)>1,\qquad
             \limsup_i\nu(E_i\cap[u]\cap H_u)\le\delta,
\end{equation}
where $[u]$ specifies exactly the coordinates in $U$. Apply \eqref{eq:h7} to the
substituted sequence $(E_i)_u$ if all its initial unions cost at most one. Use
tolerance $2^{-|U|}\delta$. The complement of the approximant costs at least $16-8$.
Take the union of its translates by the $2^{|U|}$ flips on $U$. This ignores $U$ and
has the required error since the substituted sets ignore $U$ and all costs are
flip-invariant by induction in the depth construction. If an initial union has cost
$>1$, use that union itself.

Fix a level $m$ and an error budget $\eta>0$. There is a clopen $X$ with
$\limsup_i\nu(E_i\setminus X)\le\eta$ and
\begin{equation}\label{eq:h10}
\nu((T\setminus X)_v)>1
          \quad\text{for all }v\text{ on }V,\quad \|V\|\le g(m).
\end{equation}
Build a tree rooted at the empty assignment. At node $u$ use \eqref{eq:h9}. For each
coordinate in a finite support of $H_u$ outside $U$, extend $u$ by each of its two
values whenever the enlarged domain still has norm $\le g(m)$. Give successive nodes
in breadth-first order positive error allowances of sum $\le\eta$. The tree is finite
by finite branching and compactness of the family of allowed domains, which excludes
an infinite branch. Let $X$ be the complement of the union of $[u]\cap H_u$ over the
nodes. Any prescribed $v$ in \eqref{eq:h10} can be followed down the tree while its
domain meets the current hole support outside the current domain. At stopping, the
hole ignores all of $V$, and so witnesses \eqref{eq:h10}.

For fixed $k$ start at level one and repeat the last step $M_k-1$ times, choosing each
next integer level large enough for the union of the supports obtained so far and
strictly larger than the preceding level. Use total error $\le\eta$. The intersection
of the resulting $X$'s has a rank-$k$ mark of price $e_k$ at ultrafilter-many depths.
Use the $M_k$ chosen levels and the cumulative supports, starting with the empty
support. Each pair has \eqref{eq:h3} by \eqref{eq:h10} at its left endpoint, since the
support of the corresponding $X$ is included by the right endpoint. For fixed clopens
the substitutions give only finitely many different clopens, so all strict
inequalities hold simultaneously on an ultrafilter-large set. Thus
$\limsup_i\nu(E_i)\le e_k+\eta$. This proves exhaustivity.

Every clopen cylinder has positive cost by the small-cost substitution bound of
Section~\ref{sec:unit} applied to its own word. Lemma~\ref{lem:metric} gives a Maharam
algebra with dense clopens.
\end{proof}

\section{Exhaustivity ranks and probability subalgebras}\label{sec:forest}
\subsection{The forest and the rank}
For an exhaustive submeasure let
\[
 r_{\nu,\eps}(a)=\sup\{r_{\nu,\eps}(b)+1:b\le a,\
                                      \nu(a\setminus b)>\eps\},
 \qquad \rk(\nu)=\sup_{\eps>0}r_{\nu,\eps}(1).
\]
This recursion is well founded, as an infinite descent would give
disjoint differences with costs greater than $\eps$. By
Lemma~\ref{lem:metric} any two strictly positive continuous submeasures
on a complete algebra give the same rank. Indeed each threshold for
one implies a positive threshold for the other. We use Fremlin's
convention \cite[539R--T]{F5}. For a probability the rank at each
fixed threshold is finite.

Fix $\kappa,\alpha$ as in Theorem~\ref{thm:H}. Increasing $\alpha$
if needed, assume $\alpha\ge\omega+1$.

Take $\kappa$ disjoint copies of the tree of nonempty finite strictly decreasing
sequences of ordinals below $\alpha$, ordered by initial segment, and $\kappa$
additional isolated vertices. This forest $\Gamma$ has size $\kappa$. Let $\mathcal K$
consist of its chains, including the empty set. Being a chain is closed in $2^\Gamma$
because incompatibility has a two-point witness. Every chain is finite. Thus
Section~\ref{sec:product} applies.

Fix $q>0$ in the completion and a clopen $C$ within $\nu(q)/16$ of $q$. For any
cylinder $Z$ prescribing bits on a union of at most two chains disjoint from a support
of $C$, \eqref{eq:h5} gives
\begin{equation}\label{eq:h11}
\nu(C\cap Z)\ge \nu(C)/2,\qquad
          \nu(q\wedge Z)>\nu(q)/4.
\end{equation}
Indeed substitution of the prescribed word takes $C\cap Z$ to $C$. This splits every
positive element by a fresh bit, proving atomlessness. The events
$q\wedge\{x_\gamma=1\}$ on fresh coordinates are pairwise separated by $\nu(q)/4$,
using opposite prescriptions on two singletons. Restricted clopens are dense, giving
density exactly $\kappa$ in this interval.

Take $\eps=\nu(q)/4$ and a tree copy missing the support of $C$. Set $q_\varnothing=q$
and $q_s$ equal to $q$ restricted by prescribing zero at every nonempty prefix of $s$
in this tree. For each child $s^\frown\xi$, the difference $q_s\setminus
q_{s^\frown\xi}$ prescribes these zeros and a final one, so its cost exceeds $\eps$ by
\eqref{eq:h11}. Induction gives $r_{\nu,\eps}(q_s)\ge\operatorname{last}(s)$ for
nonempty $s$ and $r_{\nu,\eps}(q)\ge\alpha$. In particular for
$\kappa=\alpha=\omega_1$ a single positive threshold witnesses uncountable rank.

\subsection{Excluding all nonseparable probability factors}

\begin{proposition}\label{pr:nonsep}
No nonzero interval of the forest algebra admits a Boolean embedding of a nonseparable probability algebra.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:defect} we can assume the embedding is complete. Suppose an interval
has a complete subalgebra carrying a strictly positive countably additive probability
of uncountable type. By Maharam's theorem \cite[331L, 332B]{F3}, after restriction to
a nonzero component we have a probability algebra $(A,\lambda)$ with unit $q>0$ and an
uncountable family of independent fair bits. Indeed a probability algebra has at most
countably many components in its decomposition, and countably many separable
components give a separable algebra. Regard $A$ as a complete subalgebra of $B\res q$.
On $A$, convergence to zero in probability implies convergence to zero in $\nu$, by
taking subsequences of summable probabilities and using continuity on their tail
joins.

We construct elements of $A$ with probabilities tending to one and costs tending to
zero. The idea is to group the independent bits into teams. Exchanging two teams costs
at most a fixed factor, while every allowed substitution can affect only a bounded
number of scores after the common coordinates are fixed. Take $k\ge1$, and put
\[
M=M_k,\qquad N=2^{k+3}M.
\]
Fix a clopen $Q$ with $\nu(Q\D q)<2^{-k}/(2M)$. We show that for \emph{any} starting
level $i$ we can find a clopen $H$ and an element $a\in A$ such that
\begin{equation}\label{eq:h12}
\begin{gathered}
\lambda(a)\le 2/N,\qquad
 \nu(H\D ((1-q)\vee a))<2^{-k}/M,\\
 \nu_{k+1,p}(H_u)>1\quad
     (p>k,\ \|U\|\le g(i),\ u\in2^U).
\end{gathered}
\end{equation}

Set $b=g(i)$. Use $N$ groups of $h$ bits each. Write $S_j$ here for the number of ones in
group $j$. Take $h$ so large that for independent fair bits
\begin{equation}\label{eq:h13}
\Pr\{S_1+2b\ge\max_j S_j\}\le2/N.
\end{equation}
Indeed the probability that some pair of scores is within $2b$ is at most
$\binom N2(4b+1)\max_t 2^{-h}\binom ht$, tending to zero. Off that event the unique
winner is uniform by symmetry. Take $h$ large enough that the exceptional probability
is at most $1/N$.

Approximate each member of the uncountable family by a clopen of error
$<2^{-k}/(2MNh)$ in $\nu$. Include the support of $Q$ in every support and close each
support under all predecessors in the forest. These are still finite sets. Pass to an
uncountable $\Delta$-system, with common root $R$ and pairwise disjoint remainders.
Distinct remainders are mutually incomparable in the forest, since an ancestor of a
vertex in a support also belongs to that support. After further thinning, the
remainders have a common finite size, their enumerations exhibit identical internal
order relations, and the truth tables of the approximants on $R$ and these enumerated
coordinates agree. We allow empty remainders and repeated supports. This uses only
finitely many patterns for a fixed size.

Select $Nh$ indices and arrange them in the prescribed groups. Any permutation of
these groups can be effected on the clopens by permuting the remainders in the
indicated order while fixing $R$ and all unused coordinates. Such a permutation and
its inverse split any chain into at most two chains in the image. Its moved portion
lies in one remainder, and there the order is preserved. Thus \eqref{eq:h6} applies.

Take $a$ to be the event in \eqref{eq:h13} on the true bits in $A$. Use tildes for
scores on the clopen approximants, and set
\[
H=(T\setminus Q)\ \cup\ \{\widetilde S_1+2b\ge\max_j\widetilde S_j\}.
\]
The first two inequalities in \eqref{eq:h12} follow from \eqref{eq:h13} and the sum of
the approximation errors, since wherever $Q$ and $q$ agree and all the bit values
agree the two expressions agree.

For the last inequality let $v$ be the part of $u$ on $R$. Consider the $N$ events
\[
\left((T\setminus Q)\cup\{\widetilde S_j=\max_l\widetilde S_l\}\right)_v.
\]
They cover $T$ and are carried into one another by the group permutations, which fix
the root. By \eqref{eq:h4} and \eqref{eq:h6}, the first has cost at least
$B_{k+1}/(2N)>1$ in $\nu_{k+1,p}$. It is contained in $H_u$. Indeed the remaining
overwritten coordinates touch at most $b$ remainders, since each chain touches at most
one, and change each score by at most $b$. This proves \eqref{eq:h12}.

Starting at level one, repeat \eqref{eq:h12} for $M-1$ steps, choosing each next level
large enough to accommodate the cumulative supports of all holes so far. Write
$H_l,a_l$ for the results. The clopen
$X=T\setminus\bigcup_l H_l$ has a rank-$k$ mark at every depth $p>k$. Use the $M$
chosen levels and cumulative supports. For each pair, the hole at its left endpoint is
supported by the right endpoint and survives the required substitutions by
\eqref{eq:h12}. Thus $\nu(X)\le2^{-k}$. But $x=q\setminus\bigvee_l a_l\in A$ satisfies
\[
\lambda(x)\ge1-2M/N,\qquad
       \nu(x)\le\nu(X)+\sum_l \nu(H_l\D ((1-q)\vee a_l))
                                   \le2^{1-k}.
\]
As $k\to\infty$, Lemma~\ref{lem:metric} gives $\nu(q\setminus x)\to0$, contradicting $\nu(q)>0$.
\end{proof}

\subsection{Homogeneity and universality}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:H}]
The group of finite bit flips is ergodic on the completion for \emph{every} family
$\mathcal K$ of Section~\ref{sec:product}. To prove this, let $b$ be invariant. For
each finite assignment $u$ the substitution map extends to the completion by uniform
continuity from Section~\ref{sec:unit}. It fixes $b$. In fact on the cylinder $[u]$ it
agrees with the identity, and on each other cylinder with the same domain it agrees
with the flip carrying that word to $u$. These identities extend from clopens.

Suppose $\nu(b),\nu(1-b)>8\delta$ with $0<\delta<1/16$. Take a clopen $C$ within
$\delta$ of $b$, with support size $\le m$, $m\ge1$. By uniform continuity for
assignments of size $\le m+4m^2$, choose a clopen $F$ within $\delta$ of $1-b$ with
$\nu(F_u)>7\delta$ for every such assignment. Then $\nu(C\cap F)<2\delta$ while
$\nu(C)>7\delta$.

Work at a common depth where these strict inequalities hold, using the finitely many
different sections of $F$. Take a cover of $C\cap F$ of price $<2\delta$. Project
marks having at least half their levels at or below $m$ onto their last supports at or
below $m$. This costs $<4\delta$ and uses at most $4m^2$ coordinates. Fix a word $u$
on these coordinates and a support of $C$ inside $C$ and outside the projections. Trim
the other marks to levels above $m$ and substitute $u$. They cover $F_u$ for
$<4\delta$, a contradiction.

For the forest no nonzero interval admits a strictly positive probability,
since its rank exceeds $\omega$. Apply Lemma~\ref{lem:kawada}.
\end{proof}

\begin{corollary}
There are at least $\kappa^+$ pairwise nonisomorphic homogeneous
examples at density $\kappa$. No family of at most $\kappa$ Maharam
algebras of density at most $\kappa$ is universal for them under Boolean
embeddings.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:defect} an embedding gives a complete embedding
into an interval. Restricting the target submeasure shows that the
rank cannot decrease under such an embedding. By \cite[539T(c)]{F5}
the ranks of the proposed family have supremum below $\kappa^+$.
Apply Theorem~\ref{thm:H} above that supremum.
\end{proof}

\subsection{The question of one random real}\label{sec:one}
Proposition~\ref{pr:nonsep} uses uncountably many independent bits to
obtain a common root of approximating supports. Does the forest algebra
add even one random real? We record a necessary condition which pinpoints
the distinction between finite lists of tests and the compact families
of tests arising here.

Fix one of the homogeneous forest examples. By homogeneity, a random factor on any
interval gives a unital complete copy $A\subseteq B$ of the atomless separable
probability algebra, with probability $\lambda$. We give a quantitative obstruction
for such a copy.

For a positive integer $b$ let $K_b$ be the assignments on domains of norm $\le b$,
viewed in $\{*,0,1\}^{\Gamma}$ with $*$ denoting an unassigned coordinate. This is
compact by Section~\ref{sec:trimming}. Write
\[
f_u(x)=\nu_{k+1}(x_u)\qquad(u\in K_b).
\]
For fixed $k,b$ these functions extend to the completion with a common modulus of
continuity. Indeed below $e_k$ the costs $\nu$ and $\nu_{k+1}$ agree, since every
cheaper cover at finite depth avoids the first $k$ ranks. Given $g(m)\ge b$, a
sufficiently cheap cover has at least $2m$ levels per mark, so trimming to levels at
least $m$ and alternating permits every such substitution at price factor two. Apply
this to symmetric differences. For each $x$ the function $u\mapsto f_u(x)$ is
continuous by uniform approximation from clopens, where it depends on finitely many
coordinates. The probability metric and submeasure metric on $A$ are uniformly
equivalent by the summable subsequence argument in both directions. On $A$ one can
therefore restrict all assignments to the countable union of supports of clopen
approximations to a countable dense set in $A$. Thus the family on $A$ is countable
and compact for pointwise convergence.

\begin{proposition}\label{pr:one}
For every sufficiently large $k$ there are $b$ and $a\in A$ such that
\begin{equation}\label{eq:h14}
\min_{u\in K_b} f_u(a)>12,\qquad
      \forall c\in A\res a,\quad
      \max_{u\in K_b}|f_u(c)-f_u(a\setminus c)|>4.
\end{equation}
The second condition fails for every finite subfamily, by Lemma~\ref{lem:bisect} in $A\res a$.
\end{proposition}
\begin{proof}
Put $M=M_k$ and let $N=2^d$ be the least power of two at least $2^{k+3}M$. For all
sufficiently large $k$ there must be some $b$ such that
\begin{equation}\label{eq:h15}
\lambda(x)\le1/N,\quad x\in A
             \quad\Longrightarrow\quad
             \min_{u\in K_b} f_u(x)\le1 .
\end{equation}
Otherwise for infinitely many $k$ we can choose, at every starting level $i$, an $x$
of probability at most $1/N$ with all costs $>1$ on $K_{g(i)}$. The minimum is
strictly above one by compactness. Approximate $x$ by a clopen $H$ within $2^{-k}/M$
in $\nu$, keeping this strict inequality by uniform continuity. Only finitely many
different $H_u$ occur, so the inequalities hold at ultrafilter-many depths. Repeat for
$M-1$ successive levels as in Proposition~\ref{pr:nonsep}. The complement of the union
of the chosen $x$'s then has probability at least $1-M/N$ and cost at most $2^{1-k}$.
This contradicts continuity of $\nu$ on $A$.

Fix $b$ from \eqref{eq:h15}. Start at $a=1$ and, whenever possible, split the current
$a$ into two parts whose $f_u$ values differ by at most four for every $u\in K_b$.
Keep a part of smaller probability. By subadditivity the new minimum is at least half
the old minimum minus two. After $j\le d$ steps the minimum is therefore at least
\[
2^{-j}B_{k+1}-4> 12
\]
by \eqref{eq:h1} and $N<2^{k+4}M$. Reaching $d$ steps would contradict \eqref{eq:h15}.
The element where splitting stops satisfies \eqref{eq:h14}.
\end{proof}

In particular, the restricted functions on $A\res a$ have no finite radius-two net in
the uniform metric with centers in the family. Such a net would give the forbidden
split by bisecting its centers. Pointwise compactness alone does not give these nets,
even for the very substitutions used here. On $B$, the functions for overwriting just
one coordinate by zero converge pointwise to the unsubstituted cost along any sequence
of distinct coordinates. They are pairwise at uniform distance at least $B_{k+1}/2$,
as seen by testing the event that one of those coordinates is one and using
\eqref{eq:h5}.

\appendix
\section{The unrestricted ccc basis}\label{sec:mathias}

We give a comparison for the basis problem once definability and
bounding are dropped. Let $\mathfrak b_{\rm ccc}$ be the least size
of a basis for all atomless ccc forcings. Write $\covM$ for the
least number of meager sets covering Baire space. An infinite
pseudointersection of a family of sets of integers is an infinite set
almost contained in every member.
\begin{theorem}\label{thm:general}

In ZFC,
\[
\cc\le\mathfrak b_{\rm ccc}\le 2^{\cc}.
\]
If $\covM=\cc$, in particular under CH, then
\[
\mathfrak b_{\rm ccc}=2^{\cc}.
\]
Under this hypothesis the same equality holds for the class of ccc forcings adding a
real below every condition, and even for the class of $\sigma$-centered forcings. The
lower bound allows arbitrary atomless ccc basis members, requiring only one condition
of each target to force the existence of a generic filter for some member.
\end{theorem}

The ZFC lower bound is Theorem~\ref{thm:B}. For the upper bound every atomless ccc
complete Boolean algebra has an atomless complete subalgebra of size $\le\cc$. Start
with $\{0,1\}$. At each step add all Boolean combinations and countable joins from the
previous stage and a proper nonzero subelement for each positive element there,
iterating through $\omega_1$ stages. Each stage has size at most $\cc$ and ccc makes
the final subalgebra complete. For the real-adding class one can start with the
Boolean values of the bits of a name forced new. In the subalgebra
the Boolean values of equality with old reals are still zero.
The upward closures of a countable
centered cover of a dense poset cover the positive part of the completion and remain
centered. Restriction then gives the property on complete subalgebras and intervals.
There are at most $2^{\cc}$ isomorphism types of Boolean algebras of size $\le\cc$.

For the other direction we combine two properties of Mathias forcing
relative to a fixed Ramsey ultrafilter. The first concerns intermediate
models. For full Mathias forcing, Lietz \cite{Lietz} applied the
canonization theorem of Pr\"omel and Voigt \cite{PrV} to show that for
every new real $x$ there is an infinite subset $y$ of the generic set
with $V[x]=V[y]$. Here thinning the reservoir must keep it in a
prescribed ground-model ultrafilter. We only need $y\in V[x]$. We
adapt the prediction argument of Goldstern and Goto \cite[\S2]{GG},
who recover a bound dominating the Mathias real. We decode the points
at which the prediction changes.

The second property distinguishes the ultrafilters. For full Mathias
forcing, Pawlikowski and Stadnicki \cite{PS} analyze ultrafilters
induced by reals even after further forcing with the Laver property.
See also Weltsch \cite[\S\S2--3]{Wel} for the comparison of generics.
For fixed Ramsey ultrafilters the separation we need is a consequence of
Halbeisen, Horvath and Shelah \cite[Proposition 2.3]{HHS}. We include
a short direct proof. The basis bound uses both properties to exclude
even a common atomless factor, which could a priori be much smaller
than either Mathias algebra.

\subsection{Pure decisions}

Let $U$ be a nonprincipal Ramsey ultrafilter on $\omega$. Every binary coloring of
pairs has a homogeneous member of $U$. Write $X\subseteq^*Y$ if $X\setminus Y$ is
finite. Given $A_i\in U$ we can take $D\in U$ with $D\setminus(i+1)\subseteq A_i$
whenever $i\in D$. Color $i<j$ by $j\in A_i$ and use the ultrafilter to rule out the
negative color. Applying this to finite initial intersections gives the P-point
property, a member of $U$ almost contained in every member of any given countable
subfamily. Also any function on $\omega$ is constant or one-to-one on some member, by
coloring for equality of values.

In $\mathbb M_U$, a condition $(s,A)$ consists of a finite increasing stem $s$ and a
reservoir $A\in U$ above it. Extensions append points from $A$ and shrink the
remaining reservoir. A pure extension leaves the stem unchanged. Conditions with the
same stem form a centered family. The generic infinite set $m$ is almost contained in
each ground-model member of $U$, by shrinking reservoirs.

For completeness, every bit can be decided by a pure extension. Given a dense open
set, rank a stem zero when some reservoir puts it in the dense set. Recursively assign
the least positive ordinal for which $U$-many immediate successors have smaller rank.
All stems are ranked. Otherwise one could diagonalize to keep every extension of an
unranked stem unranked, contradicting density. Here and below, to impose a reservoir
requirement for each stem $t$, intersect the finitely many requirements for stems
contained in $[0,i]$ and diagonalize in $i$. Starting above a fixed stem, also
intersect its own requirement.

Use the dense set deciding the bit. Color rank-zero stems by their decision, unique by
compatibility. At higher ranks inherit the color of $U$-many lower-rank successors.
Diagonalize once more so that until rank zero every next point decreases rank and
preserves color, and the subsequent reservoir is inside the one witnessing the
decision. The generic stem eventually reaches rank zero. This proves pure decision.

\subsection{Decoding a subsequence}

\begin{lemma}\label{lem:decode}
Below any condition forcing $\dot x\in2^\omega$ new, a pure extension forces that a
ground-model Borel function of $\dot x$ codes an infinite subset of $m$.
\end{lemma}
\begin{proof}
Take the name total, with a default value off the starting condition. For each stem
$t$ let $x_t\in2^\omega$ consist of the unique pure decisions, one bit at a time. A
single pure extension decides any prescribed finite initial segment this way. In
particular
\[
\lim_{n\to U}x_{t^\frown n}=x_t .
\]
Choose strictly increasing integers $h(d)$ so that length $h(d)$ distinguishes all
distinct predictions $x_t$ for stems $t\subseteq[0,d]$.

Fix the starting condition $(s,A)$. Shrink to $D\in U$ inside $A$ such that for each
$d\in D$, each $t$ extending $s$ with new entries in $D$ and $\max t=d$, the condition
$(t,D\setminus(d+1))$ forces $\dot x$ to agree with $x_t$ up to length $h(d)$. Indeed
for each $d$ impose the finitely many pure decision requirements at stems ending in
$d$ and diagonalize.

Along the actual generic path below $(s,D)$, consider the changes of prediction as
points of $m\setminus s$ are appended. Between two appended points of $m$ there can be
unused points of $D$. To handle these, require also, for all $d<n$ in $D$ and all
stems $t\subseteq[0,d]$, that $x_{t^\frown n}$ and $x_t$ agree up to length $h(d)$.
This follows by the same diagonalization from the displayed limit.

Start with prediction $x_s$. At the next change, say on appending $n\in D$, the first
disagreement of $\dot x$ with the current prediction belongs to
\[
[h(d),h(n)),
\]
where $d$ is the predecessor of $n$ in \emph{$D$}, using left endpoint zero if none.
When $d$ exists the lower bound follows from the additional requirement, since the
previous stem lies below or at $d$. The upper bound follows from the distinguishing
property and the decision at the new stem. These intervals identify $n$ uniquely. The
first $h(n)$ bits of $\dot x$ then identify the new prediction uniquely among the
distinct $x_t$ for $t\subseteq[0,n]$. Thus we can repeat the decoding without knowing
the skipped stem entries. The predictions converge to $\dot x$ and change infinitely
often, since an eventual constant would be a ground-model real. Each decoding step
uses a countable search with finite tests, giving the Borel function, with any default
on failure.
\end{proof}

\subsection{Which ultrafilter can be diagonalized?}

To see the implication from \cite[Proposition 2.3]{HHS}, suppose a
condition adds an infinite pseudointersection $Y$ of a nonisomorphic
Ramsey ultrafilter. In that extension force with $([Y]^\omega,\subseteq^*)$.
This countably closed forcing adds no reals and has the Laver property.
Its generic filter generates a Ramsey ultrafilter on $\omega$ containing
$Y$, since homogeneous refinements are dense for each coloring of
pairs. This extends the second ground-model ultrafilter to a Q-point,
contradicting the cited proposition. Here a Q-point has a member
meeting each cell of any given partition into finite sets at most
once, a property implied by Ramseyness.

\begin{lemma}\label{lem:RK}
For Ramsey ultrafilters $U,V$, if a condition of $\mathbb M_U$ forces an infinite
pseudointersection of all ground-model members of $V$, then $V=f_*U$ for a
ground-model function $f:\omega\to\omega$. Consequently $V$ is isomorphic to $U$ by a
permutation.
\end{lemma}
\begin{proof}
Suppose there is no such function. Let $\dot Y$ be the name for the infinite set and
$Y_t$ the pure-decision predictions for its characteristic function. Here
$f_*U=\{C:f^{-1}(C)\in U\}$. For each $t$ with $Y_t$ finite put
\[
D_t=\{n>\max t:Y_{t^\frown n}\setminus Y_t
                                                    \ne\varnothing\}.
\]
When $D_t\in U$, let $f_t(n)$ pick the least point of this difference on $D_t$,
extending arbitrarily elsewhere. Its image ultrafilter $f_{t*}U$ is nonprincipal by
convergence to $Y_t$.

Choose $C\in V$ satisfying both requirements below.

\begin{itemize}
\item For every infinite $Y_t$, the set $Y_t\setminus C$ is infinite.
\item For every $f_t$ just defined, $\{n:f_t(n)\notin C\}\in U$.
\end{itemize}

Indeed for each infinite $Y_t$ there is a member of $V$ omitting infinitely many of
its points, by partitioning it into two infinite sets. For each $f_t$ take a member of
$V$ outside $f_{t*}U$. Take a pseudointersection in the ultrafilter $V$ of these
countably many requirements. Nonprincipality of the image ultrafilters preserves the
second requirement.

Strengthen the condition to $(s,A)$ forcing $\dot Y\setminus C\subseteq[0,K]$ for some
$K$. At every stem reachable from this condition, $Y_t\subseteq C\cup[0,K]$ by pure
decision, so $Y_t$ is finite. If $D_t\in U$, some $n$ in $A\cap D_t$ has $f_t(n)\notin
C$ and $f_t(n)>K$, contradicting the prediction at the reachable successor. Thus
$U$-many successors have prediction contained in $Y_t$. Diagonalize these requirements
in $A$ and simultaneously require the decisions of length $d+1$ at stems ending in $d$
as in Lemma~\ref{lem:decode}. This forces $\dot Y\subseteq Y_s$, a contradiction.

Finally, a function inducing a nonprincipal image is injective on some member of $U$.
Shrink this member so that both it and its image have infinite complements, and extend
the restriction to a permutation.
\end{proof}

\begin{corollary}
For nonisomorphic Ramsey ultrafilters the two Mathias completions have no common
atomless complete subalgebra on any nonzero intervals.
\end{corollary}
\begin{proof}
Indeed a common factor is $\sigma$-centered, hence adds a real. To see this, extend a
countable centered cover to a countable family of ultrafilters meeting every positive
element. Each misses some countable maximal antichain, since the complements of an
ultrafilter are dense in an atomless algebra and ccc gives a countable maximal
antichain there. The indices chosen by the generic on these antichains code a new
binary real. A positive condition deciding them all would belong to some listed
ultrafilter, contradicting the corresponding choice.

Read this real in the $\mathbb M_U$ extension. By Lemma~\ref{lem:decode} some positive
condition forces a fixed ground-model Borel function of it to be an infinite
pseudointersection of $U$. The Boolean value of this assertion belongs to the common
factor, since for each member of $U$ the test is Borel and the meet over $U$ is
preserved by complete embeddings. Thus a positive condition on the other side forces
the same assertion, contradicting Lemma~\ref{lem:RK}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:general}]
Under $\covM=\cc$ there are $2^\cc$ Ramsey ultrafilters by
Canjar \cite[p.~237]{Can}. Here is the category argument. Enumerate
all binary colorings of pairs in length $\cc$. Construct a binary tree
of free filters, starting with the cofinite filter and taking unions
at limits. Along a branch add one generator per step. At each stage
below $\cc$ the current filter has a base of size less than $\cc$.

Given the current coloring $c$, extend the filter temporarily to a
free ultrafilter $W$. Choose $i<2$ so that the set
\[
 D=\{n:\{m>n:c(\{n,m\})=i\}\in W\}
\]
belongs to $W$. The tree of increasing finite $i$-homogeneous sequences
from $D$ has a set of immediate successors in $W$ at every node.
Its branch space is homeomorphic to Baire space. For each basic filter
set the requirement to hit it infinitely often at both even and odd
positions is comeager, since one can always extend to make another
such hit. Thus one branch meets all the requirements. Its even and odd
subsequences give disjoint homogeneous sets which separately extend
the current filter freely. Use them as the two successor generators.

Every full branch gives a free filter containing a homogeneous set for
every coloring. Color a pair by membership of its smaller entry in a
given subset of $\omega$ to see that the filter is already an
ultrafilter. Distinct branches split at some stage, and there are only
$\cc$ permutations, giving $2^\cc$ isomorphism types.

By the proof of Theorem~\ref{thm:B}, one atomless ccc forcing accounts for at most
countably many of the corresponding Mathias forcings. This proves the lower bound.
Each Mathias forcing is atomless, $\sigma$-centered and adds a real, giving all the
stated cases. In ZFC the same counting argument gives a lower bound by the number of
isomorphism types of Ramsey ultrafilters when that number is uncountable.
\end{proof}

\end{document}